\documentclass[11pt]{article}

\usepackage[letterpaper,left=1.12in,right=1.12in,top=1.00in,bottom=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\usepackage{cite}

\hypersetup{
    colorlinks=true,
    linkcolor=blue,
    filecolor=blue,
    urlcolor=blue,
    citecolor=cyan,
    pdftitle={Some results on a weaker form of Erdős Problem 59},
    pdfauthor={Wanfang Chen and Jiabao Yang}
}
\definecolor{linkblue}{RGB}{23,66,124}
\definecolor{leafgreen}{RGB}{0,103,89}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}{Lemma}[section]
\newtheorem{claim}{Claim}[section]
\newtheorem{proposition}{Proposition}[section]
\newtheorem{conjecture}{Conjecture}[section]
\newtheorem{corollary}{Corollary}[section]
\newtheorem{question}{Question}[section]

\allowdisplaybreaks
\numberwithin{equation}{section}
\setlist[enumerate]{label=\textnormal{(\roman*)},leftmargin=2.3em,itemsep=2pt,topsep=4pt,parsep=0pt}
\newcommand{\calA}{\mathcal A}
\newcommand{\calF}{\mathcal F}
\newcommand{\calH}{\mathcal H}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ee}{\mathrm e}
\newcommand{\Rr}{\mathcal R}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\GL}{\operatorname{GL}}

\begin{document}

\title{Some results on Erdős Problem~59: Counting $H$-free graphs}

\author{Wanfang Chen\footnote{Email: chenwanfang@ustc.edu.cn}\\
\small School of Mathematical Sciences, University of Science and Technology of China,\\
\small Hefei 230026, P.R. China\\[0.8em]
Jiabao Yang\footnote{Email: jbyang1215@nju.edu.cn}\\
\small School of Mathematics, Nanjing University, Nanjing 210093, P.R. China}

\date{}

\begingroup
\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or\dagger\else\@arabic{#1}\fi}}
\makeatother
\maketitle
\endgroup

\vspace{1.1em}
\begin{abstract}
Let $f_n(H)$ count the labeled $H$-free graphs on $n$ vertices, and let $\ex(n,H)$ be the maximum number of edges in such a graph.
A weaker form of Erdős Problem~59 asks whether $\log f_n(H)=O(\ex(n,H))$ for every fixed bipartite graph $H$ containing a cycle.
We propose a connected counterexample.
Under these assumptions, $\log f_n(H)$ has order $\ex(n,H)\log n$ throughout intervals $[n_0,n_0^{1+\delta}]$ for some $\delta>0$ and arbitrarily large $n_0$.
For the same $H$, the ratio $e(G)/\ex(n,H)$ for a uniformly chosen $H$-free graph $G$ can converge in probability to any prescribed value in $[0,1]$ along a subsequence.
This would disprove the lower and upper bounds conjectured by Balogh, Bollobás, and Simonovits.
The construction would also disprove the balanced Erdős--Simonovits conjecture of Morris and Saxton even for pairs of adjacent edges.
We also prove the conjecture of Balogh, Bollobás, and Simonovits whenever $\ex(n,H)=\Theta(n^\alpha)$ for some real number $\alpha$.
\end{abstract}
\noindent\textbf{Keywords.} Turán number, typical edge count, balanced supersaturation, graph container.\\
\noindent\textbf{2020 Mathematics Subject Classification.} 05C30, 05C35, 05C80.

\section{Introduction}\label{sec:intro}
All graphs in this paper are finite and simple.
For a positive integer $n$, let $[n]=\{1,\ldots,n\}$.
For a graph $G$, its vertex set, edge set, number of vertices, and number of edges are denoted by $V(G)$, $E(G)$, $v(G)$, and $e(G)$, respectively.
A graph is $H$-free if it contains no copy of $H$.
Let $\calF_n(H)$ be the family of $H$-free graphs on $[n]$, let $f_n(H)=|\calF_n(H)|$, and let $f_{n,m}(H)$ count those with exactly $m$ edges.
The Turán number $\ex(n,H)$ is the maximum number of edges in a graph in $\calF_n(H)$. 
Throughout the paper, log denotes the logarithm to base 2, while ln denotes the natural logarithm.

\subsection{Three conjectures}

\noindent\textbf{Counting.}
Every spanning subgraph of an extremal graph is $H$-free, so $f_n(H)\ge 2^{\ex(n,H)}$.
If $H$ is nonbipartite, then
\[
 f_n(H)=2^{(1+o(1))\ex(n,H)}.
\]
Erdős, Kleitman, and Rothschild~\cite{EKR} proved this for complete graphs, and Erdős, Frankl, and Rödl~\cite{EFR} extended it to all nonbipartite graphs.

Erdős Problem~59~\cite{Bloom} asks whether this estimate holds for every graph $H$ containing a cycle.
Morris and Saxton~\cite[Proposition~1.4]{MS} gave a negative answer. Writing $C_j$ for the cycle of length $j$, they showed that, for some $c>0$ and infinitely many $n$,
\[
 f_n(C_6)\ge 2^{(1+c)\ex(n,C_6)}.
\]
Their example leaves open the possibility of replacing $1+o(1)$ in the exponent by a constant depending only on $H$.
Balogh, Morris, and Samotij~\cite[Conjecture~4.1]{BMSsurvey} trace the following conjecture to Kleitman and Winston~\cite{KW}.
Ferber, McKinley, and Samotij~\cite[Question~1]{FMS} ask the same question.

\begin{conjecture}[A weaker form of Erdős Problem~59]\label{conj:count}
For every bipartite graph $H$ containing a cycle, there is a constant $C=C(H)>0$ such that
\[
 f_n(H)\le 2^{C\ex(n,H)}
\]
for every positive integer $n$.
\end{conjecture}

Kleitman and Winston~\cite{KW} proved that $\log f_n(C_4)=O(n^{3/2})$.
For the complete bipartite graph $K_{s,t}$ with $2\le s\le t$, Balogh and Samotij~\cite{BS} showed that $\log f_n(K_{s,t})=O(n^{2-1/s})$.
Morris and Saxton~\cite{MS} proved that $\log f_n(C_{2\ell})=O(n^{1+1/\ell})$ for each $\ell\ge2$.
Yang~\cite{Yang4,Yang} obtained the stronger estimate $\log f_n(H)=(1+o(1))\ex(n,H)$ for $K_{2,t}$ with $t\ge2$, including $C_4$, and for $K_{3,3}$.

For every graph $H$ containing a cycle, Ferber, McKinley, and Samotij~\cite[Theorem~2]{FMS} proved that $\ex(n,H)=O(n^\alpha)$ implies $\log f_n(H)=O(n^\alpha)$.
Thus Conjecture~\ref{conj:count} holds whenever $\ex(n,H)=\Theta(n^\alpha)$ for some real $\alpha$.

\medskip
\noindent\textbf{The typical number of edges.}
A uniformly chosen spanning subgraph of an extremal graph contains each edge independently with probability $1/2$.
What happens if we choose $G_n$ uniformly from $\calF_n(H)$?
A property holds for almost all members of $\calF_n(H)$ if the probability that $G_n$ has the property tends to one as $n\to\infty$.

As Balogh and Samotij~\cite{BS4} observed, if $H$ is nonbipartite, then almost all $G\in\calF_n(H)$ have $(1/2+o(1))\ex(n,H)$ edges.
For bipartite graphs containing a cycle, Balogh, Bollobás, and Simonovits~\cite[Conjectures~32 and~34]{BBS} conjectured a lower bound and an upper bound.

\begin{conjecture}[Balogh, Bollobás, and Simonovits~\cite{BBS}]\label{conj:BBS}
For every bipartite graph $H$ containing a cycle, there is a constant $c=c(H)>0$ such that almost all $G\in\calF_n(H)$ satisfy
\begin{equation}\label{eq:interval}
 c\ex(n,H)\le e(G)\le (1-c)\ex(n,H).
\end{equation}
\end{conjecture}

For $C_4$, the lower bound follows from the work of Kleitman and Winston~\cite{KW} and Füredi~\cite{Fu4}.
Balogh and Samotij~\cite{BS4} proved the upper bound with an exceptional proportion of at most $2^{-\Omega(n^{3/2})}$.
They later showed that, for some absolute constant $\eps>0$ and each fixed $t\ge2$, almost all $G\in\calF_n(K_{2,t})$ satisfy
\[
 \ex(n,K_{2,t})/12\le e(G)\le(1-\eps)\ex(n,K_{2,t})
\]
and proved the lower bound in~\eqref{eq:interval} for $K_{s,t}$ whenever $2\le s\le t$ and $t>(s-1)!$~\cite{BS}.
For $K_{3,3}$, they obtained the lower bound $\ex(n,K_{3,3})/20$~\cite{BS33}.

For $C_6$, Morris and Saxton~\cite{MS} attribute both bounds to a manuscript of Kleitman and Wilson.
For each fixed $\ell\ge2$, Morris and Saxton~\cite[Theorem~1.3]{MS} showed that the number of $C_{2\ell}$-free graphs with $o(n^{1+1/\ell})$ edges is $2^{o(n^{1+1/\ell})}$.
Comparison with $f_n(C_{2\ell})\ge 2^{\ex(n,C_{2\ell})}$ gives the lower bound in~\eqref{eq:interval} whenever $\ex(n,C_{2\ell})=\Omega(n^{1+1/\ell})$, in particular for $C_{10}$.

\medskip
\noindent\textbf{Balanced supersaturation.}
To count $H$-free graphs by the container method, one seeks a family of copies of $H$ in which no small set of edges occurs too often.
Given a family $\calH$ of copies of $H$ in $G$ and a set $S\subseteq E(G)$, let
\[
 d_{\calH}(S)=\bigl|\{H'\in\calH:S\subseteq E(H')\}\bigr|.
\]

\begin{conjecture}[Morris and Saxton~\cite{MS}]\label{conj:balanced}
For every bipartite graph $H$, there are constants $C,\eps>0$ and a positive integer $k_0$ such that the following holds.
If $G$ is an $n$-vertex graph with $e(G)=k\ex(n,H)>0$ for some $k\ge k_0$, then $G$ contains a nonempty family $\calH$ of copies of $H$ such that
\begin{equation}\label{eq:balanced}
 d_{\calH}(S)\le
 \frac{C|\calH|}{k^{(1+\eps)(|S|-1)}e(G)}
 \qquad(S\subseteq E(G),\ 1\le |S|\le e(H)).
\end{equation}
\end{conjecture}

For $|S|=1$, the bound in~\eqref{eq:balanced} is $C/e(H)$ times the average number of copies per edge.
Each additional edge in $S$ reduces the bound by a factor of $k^{1+\eps}$.
Morris and Saxton~\cite[Proposition~1.7]{MS} proved that, for each bipartite $H$ containing a cycle, Conjecture~\ref{conj:balanced} implies Conjecture~\ref{conj:count}.

\subsection{Main results}

Counting all graphs with at most $\ex(n,H)$ edges gives
\[
 f_n(H)\le \sum_{m=0}^{\ex(n,H)}\binom{\binom n2}{m}
 \le \bigl(\ex(n,H)+1\bigr)n^{2\ex(n,H)}.
\]
Thus $\log f_n(H)/\ex(n,H)=O(\log n)$ for $n\ge2$ when $H$ contains a cycle.
We propose a connected graph for which this order is attained and for which the typical number of edges can be prescribed along a sequence of orders.
The construction uses the incidence graphs of Kang, Wang, and Zhao~\cite{KWZ2}.

\begin{theorem}\label{thm:sparse}
There is a connected bipartite graph $H$ containing a cycle with the following properties.
\begin{enumerate}
\item For some $c,\delta_0>0$ and arbitrarily large integers $n_0$,
\begin{equation}\label{eq:largecount}
 f_n(H)\ge 2^{c\ex(n,H)\log n}
 \qquad\text{for every integer } n_0\le n\le n_0^{1+\delta_0}.
\end{equation}
\item For every $\lambda\in[0,1]$ there is a sequence $n_i\to\infty$ such that
\[
 \frac{e(G_{n_i})}{\ex(n_i,H)}\xrightarrow{\mathrm p}\lambda.
\]
\end{enumerate}
\end{theorem}

Part~(i) would disprove Conjecture~\ref{conj:count}.
In part~(ii), convergence in probability to $0$ and to $1$ along different sequences would disprove the lower and upper bounds in Conjecture~\ref{conj:BBS}, respectively.

The graph $F$ constructed in Section~\ref{sec:forbid} is a subgraph of the graph $H$ in Theorem~\ref{thm:sparse}.
For both graphs, the obstruction to balanced supersaturation already occurs for pairs of adjacent edges.

\begin{theorem}\label{thm:balanced}
Let $B\in\{F,H\}$.
For arbitrarily large integers $\kappa$, there is an $n$-vertex graph $G$ with $e(G)=\kappa\ex(n,B)>0$ such that every nonempty family $\calH$ of copies of $B$ in $G$ admits a pair of adjacent edges $e,e'$ with
\[
 d_{\calH}(\{e,e'\})\ge\frac{|\calH|}{2\kappa e(G)}.
\]
\end{theorem}

Under these hypotheses, Conjecture~\ref{conj:balanced} is false for both $F$ and $H$.
Indeed, set $k=\kappa$ in~\eqref{eq:balanced}. For $\kappa^\eps>2C$, the bound in Theorem~\ref{thm:balanced} exceeds the proposed upper bound for $|S|=2$.

\medskip
\noindent\textbf{Positive results.}
The next two results are unconditional.
For $0<\eps<1$, let $\calF_n^\eps(H)$ denote the family of graphs in $\calF_n(H)$ with at least $(1-\eps)\ex(n,H)$ edges.

\begin{theorem}\label{thm:upper}
Let $H$ be a fixed bipartite graph containing a cycle.
If $f_n(H)=2^{O(\ex(n,H))}$, then there exist constants $0<\eps<1$ and $\eta>0$ such that, for all sufficiently large $n$,
\[
 |\calF_n^\eps(H)|\le 2^{-\eta\ex(n,H)} f_n(H).
\]
\end{theorem}


For the lower bound we have the Following result.

\begin{theorem}\label{thm:main}
Let $H$ be a fixed bipartite graph containing a cycle.
If $\ex(n,H)=\Theta(n^\alpha)$ for some real $\alpha$, then there exist constants $c,\eta>0$ such that, for all sufficiently large $n$, all but at most $2^{-\eta\ex(n,H)}f_n(H)$ graphs in $\calF_n(H)$ satisfy~\eqref{eq:interval}.
\end{theorem}

Together with the counting theorem of Ferber, McKinley, and Samotij~\cite{FMS} and the supersaturation theorem of Jiang and Longbrake~\cite[Theorem~2.1]{JL}, this gives all three conjectures in the power-law case.
Corollary~\ref{cor:scale} gives a common sufficient condition in terms of the growth of $\ex(n,H)$ under multiplication of $n$ by a fixed integer.
Whether the counting bound alone implies the lower bound in~\eqref{eq:interval} remains open (Question~\ref{q:global-lower}).

\section{Matching lifts and the counting argument}\label{sec:outline}

For a vertex $x$ of a graph $G$, let $N_G(x)$ be its neighborhood and let $d_G(x)=|N_G(x)|$.
Write $\Delta(G)$ for the maximum degree of $G$.
For $U\subseteq V(G)$, let $d_G(x,U)=|N_G(x)\cap U|$ and let $G[U]$ be the subgraph induced by $U$.
For disjoint sets $U,V\subseteq V(G)$, let $G[U,V]$ be the bipartite graph with parts $U,V$ and all edges of $G$ between them, and put $e_G(U,V)=e(G[U,V])$.
For positive quantities $X,Y$, we write $X\asymp Y$ if $X/Y$ is bounded above and below by positive constants.

We first prove the general lower bound on the typical number of edges mentioned in Section~\ref{sec:intro}.
Let $H$ be a fixed graph containing a cycle, choose $G$ uniformly from $\calF_n(H)$, and put $m=\lfloor\ex(n,H)/(4\log n)\rfloor$.
Since $f_n(H)\ge 2^{\ex(n,H)}$ and $\ex(n,H)\ge n-1$, we have
\[
 \mathbb{P}\bigl(e(G)\le m\bigr)
 \le \frac{(m+1)n^{2m}}{2^{\ex(n,H)}}
 \le \exp\bigl(-\Omega(\ex(n,H))\bigr).
\]

We next describe the graphs used for the counting lower bound.
Given a graph $\Gamma$ and a positive integer $t$, replace each vertex $x$ by a set $V_x$ of $t$ vertices, where the sets $V_x$ form a fixed partition of $[tv(\Gamma)]$.
For each $xy\in E(\Gamma)$ choose a perfect matching between $V_x$ and $V_y$, independently of the other choices.
The union of these matchings is a lift of $\Gamma$, and the sets $V_x$ are its fibers.
A graph homomorphism is locally injective if its restriction to the neighborhood of each vertex is injective.
The projection $\pi$ that maps $V_x$ to $x$ is such a homomorphism, since every vertex of $V_x$ has exactly one neighbor in $V_y$ for each $y\in N_\Gamma(x)$ (Figure~\ref{fig:lift}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=0.69cm,pt/.style={circle,fill=linkblue,inner sep=2.1pt}]
\draw[thick] (0,0)--(1.35,0)--(2.7,0);
\foreach \x/\n in {0/x,1.35/y,2.7/z} \node[pt,label=below:$\n$] at (\x,0){};
\draw[->,semithick] (5,0)--node[above]{$\pi$}(3.45,0);
\foreach \x/\n in {6/x,8/y,10/z}{
 \draw[rounded corners=6pt,fill=linkblue!4,draw=linkblue!35] (\x-.26,-1.42) rectangle (\x+.26,1.42);
 \node at (\x,1.92) {$V_{\n}$};
}
\draw[thick] (6,1)--(8,0) (6,0)--(8,-1) (6,-1)--(8,1);
\draw[thick,leafgreen] (8,1)--(10,1) (8,0)--(10,-1) (8,-1)--(10,0);
\foreach \x in {6,8,10} \foreach \y in {-1,0,1} \node[pt] at (\x,\y){};
\end{tikzpicture}
\caption{A lift of a path for $t=3$. Each vertex of $V_y$ has one neighbor in $V_x$ and one in $V_z$.}
\label{fig:lift}
\end{figure}

For fixed fibers the lift determines each matching.
Hence there are exactly $(t!)^{e(\Gamma)}$ labeled lifts, each with $te(\Gamma)$ edges.
If all these lifts are $F$-free and $\ex(n,F)=O(te(\Gamma))$ for $n=tv(\Gamma)$, then $\log f_n(F)/\ex(n,F)=\Omega(\log t)$ as $t\to\infty$.
To estimate the typical number of edges, we also need an upper bound on the number of $F$-free graphs with fewer edges.

For any graph $B$ and $0<x\le1$, write
\[
 Z_{n,B}(x)=\sum_{G\in\calF_n(B)}x^{e(G)}.
\]
There are at most $x^{-m}Z_{n,B}(x)$ members with at most $m$ edges, since each contributes at least $x^m$.

\begin{lemma}\label{lem:count}
Let $0<\eps<1$, let $F$ have at least one edge and no isolated vertices, and suppose every lift of $\Gamma$ is $F$-free. Put $v_*=v(\Gamma)$, $d=e(\Gamma)/v_*$ and $t=n/v_*\ge1$, not necessarily integral. Then for every integer $0\le z\le n$,
\[
 \ln f_z(F)\ge zd\ln t-2nd.
\]
If $\ln Z_{n,F}(1/t)\le Knd$, the number of $F$-free graphs on $[n]$ with at most $(1-\eps)nd$ edges, divided by $f_n(F)$, is at most $\exp((K+2-\eps\ln t)nd)$.
\end{lemma}

\begin{proof}
Take a lift with fiber size $j=\lfloor z/v_*\rfloor$, adding isolated vertices, or just the empty graph if $j=0$.
The series for $\exp(t)$ gives $t^j/j!\le\exp(t)$. Hence
\[
 \ln f_z(F)\ge e(\Gamma)\ln(j!)\ge v_*d(j\ln t-t)
 \ge zd\ln t-2nd,
\]
since $z-jv_*<v_*$ and $\ln t\le t$. For the second assertion use $x=1/t$ above and take $z=n$ in the lower bound.
\end{proof}

To see how we will bound $Z_{n,F}(1/t)$, fix a vertex on one side of a bipartite graph with a locally injective homomorphism to another graph.
Among the $w$ vertices mapped to a given neighbor of its image, we may choose at most one neighbor. The total weight of these choices is $1+w/t$.
Section~\ref{sec:orders} uses this observation for almost all edges, including when $t$ grows arbitrarily slowly.

The next four sections construct the graphs and the maps needed for this count.
We give the parameters and the geometric notation here.

We fix a sufficiently large prime $k\equiv1\pmod{117}$ and use the parameters
\[
 \eta=k^{-1/2},\quad \delta=k^{-1/4},\quad \nu=1-117/k,\quad
 \beta_0=\nu-1/(20k^2)\quad \text{and} \quad a=\nu/(1+\nu).
\]
Put $\ell=2k$ and $N=\sqrt n$.
We take $k$ large enough that $\delta>10^4\eta$ and $5000\eta<10^{-15}$.
For subgraphs of a graph on $n$ vertices, we keep the same value of $N$.

In the projective plane over a field $K$, we represent both points and lines by nonzero column vectors of length three, up to proportionality.
Write $\sim_{\rm pr}$ for equality up to a nonzero scalar, for both vectors and matrices.
We normalize a vector by scaling its first nonzero entry to one.
A point $P$ lies on a line $j$ if and only if $j^{\mathsf T}P=0$.
Let $\GL_3(K)$ be the group of invertible $3\times3$ matrices over $K$.
A change of coordinates $U\in\GL_3(K)$ acts on points by $U$ and on lines by $U^{-\mathsf T}=(U^{-1})^{\mathsf T}$.
Interchanging the roles of points and lines gives the dual plane.

The incidence graph of this plane has the points and lines as its two vertex classes, with an edge for each incident point-line pair.
A drawing of a bipartite graph over $K$ is a locally injective homomorphism to this incidence graph that takes one vertex class to points and the other to lines.
We use the following weighted form of the incidence bound in~\cite[(2.1)]{KWZ2}.

\begin{lemma}\label{lem:incidence}
Give the points $P$ and lines $j$ of the projective plane of order $q$ real weights $u_P,w_j$, respectively. Then
\[
 \left|\sum_{P\in j}u_Pw_j-\frac1q\sum_P u_P\sum_j w_j\right|
 \le\left(q\sum_P u_P^2\sum_j w_j^2\right)^{1/2}.
\]
For sets $X,Y$ of points and lines, taking their indicator functions gives
$\bigl|I(X,Y)-|X||Y|/q\bigr|\le\sqrt{q|X||Y|}$, where $I(X,Y)$ counts their incidences.
\end{lemma}

\begin{proof}
Put $W=\sum_jw_j$ and $b_P=\sum_{j\ni P}w_j$.
Each line contains $q+1$ points and two distinct lines meet once. Thus
$\sum_P b_P=(q+1)W$ and $\sum_P b_P^2=q\sum_jw_j^2+W^2$.
Since there are $q^2+q+1$ points, expanding the square gives
\[
 \sum_P(b_P-W/q)^2=q\sum_jw_j^2-(q-1)W^2/q^2.
\]
Apply Cauchy--Schwarz to $\sum_Pu_P(b_P-W/q)$.
\end{proof}

\section{Incidence graphs over selected finite fields}\label{sec:arith}

The first class uses fields whose orders lie in widely separated intervals. The second, from Kang, Wang, and Zhao~\cite{KWZ2}, supplies graphs of every sufficiently large order.
Put $\nu_1=\nu$ and $\nu_2=\nu-\sqrt{2}/(10^4k^2)$.

\begin{lemma}[Lidl and Niederreiter~\cite{Fields}]\label{lem:arithff}
For a finite field extension $K/L$ of degree $d$ with $L$ finite, $K^\times$ is cyclic, the automorphism $x\mapsto x^{|L|}$ generates the Galois group of order $d$, and every intermediate degree divides $d$.
The trace $\operatorname{Tr}_{K/L}$ is the sum of the $d$ automorphisms, counting repeated values with multiplicity. The pairing $(x,y)\mapsto\operatorname{Tr}_{K/L}(xy)$ is nondegenerate.
\end{lemma}

Let $s=2^j$. By Xylouris~\cite{Xyl}, the least prime congruent to $1$ modulo $s^{10}$ is $O(s^{52})$.
Applying the same result modulo $117^j$ gives arbitrarily large primes $k$ as required in Section~\ref{sec:outline}.
Since $s^{10},\ldots,s^{53}$ are composite, for some fixed $D_0\in\{10,\ldots,52\}$, infinitely many $j$ admit a prime $p$ with
\[
 s^{D_0}<p<s^{D_0+1},\qquad s\mid p-1.
\]
For such pairs with $j$ above a fixed sufficiently large cutoff, call $q=m^k$, $m=p^s$, admissible.
If $q'$ corresponds to $s'>s$, then $s'\ge2s$, so
\begin{equation}\label{eq:gap}
 \log q'>kD_0s'\log s'>\frac{2D_0}{D_0+1}\log q.
\end{equation}

We recall the definitions in~\cite[Section~2.1]{KWZ2}.
A model consists of a finite field $K$, selected points and lines of its projective plane with all their incidences, and possibly additional data.
Given a finite field $R$, an assignment chooses a model, a map $x\mapsto\widehat x$ from $R$ to $K$, and a matrix $U\in\GL_3(K)$.
The field conditions require preservation of $0,1$, each sum, each product, and each inequality $x\ne y$, one condition per fact.
For marked sets $\mathcal P,\mathcal L$ of points and lines over $R$, require also
$\widehat P\sim_{\rm pr} UP'$ for each $P\in\mathcal P$ and
$\widehat j\sim_{\rm pr}U^{-\mathsf T}j'$ for each $j\in\mathcal L$,
with $P',j'$ selected in the model. Hats act entrywise on normalized representatives.
Each marked object gives one condition.
A list is consistent with a model class up to $b$ conditions if every sublist of at most $b$ holds in one assignment from that class. The assignment may depend on the sublist.

\begin{proposition}\label{prop:model}
There are classes $\mathcal M_1,\mathcal M_2$ and constants $b_0,C_0$ with the following properties.
\begin{enumerate}
\item For each admissible $q$, some model in $\mathcal M_1$ over $\mathbb F_q$ has $A(q)\asymp q^{1+\nu}$ points and $B(q)\sim q^{1+\nu}$ lines, with $B(q)\le q^{1+\nu}$.
For every sufficiently large $n$, some model in $\mathcal M_2$ has $n$ vertices and $\Omega(n^{1+\nu_2/(1+\nu_2)})$ edges.
\item Let $q=|R|$ be sufficiently large. Suppose the field conditions and the conditions on the marked points and lines are consistent with $\mathcal M_i$ up to $b_0$ conditions, $|\mathcal P|,|\mathcal L|\ge q^{1+\beta_0}$, and a line in $\mathcal L$ contains at least $q^{\beta_0}+1$ marked points.
Then $q=m^k$ for some integer $m$, $|\mathcal L|\le q^{1+\nu_i}$, each line contains at most $C_0m^{k-117}+1$ marked points, and $\mathcal L$ is covered by at most $m^{k-1}$ lines in the dual plane.
If $i=1$, then $q$ is admissible, $|\mathcal P|\le A(q)$ and $|\mathcal L|\le B(q)$.
\end{enumerate}
\end{proposition}

For $\mathcal M_2$ this is~\cite[Proposition~2.1]{KWZ2}. We give the changes for $\mathcal M_1$, using the arithmetic construction suggested in~\cite{Gap}.

\subsection{The table over the smaller field}

For an admissible $q$, let $L=\mathbb F_{p^s}$, $E=\mathbb F_p$, $\sigma x=x^p$, and $T=\operatorname{Tr}_{L/E}/s$.
Choose $\gamma\in E^\times$ of order $s$ and $z\in L^\times$ with $\sigma z=\gamma z$.
Such a $z$ exists by cyclicity, since $\gamma^{(p^s-1)/(p-1)}=\gamma^s=1$.
The $s$ eigenvectors $z^i$ for $0\le i<s$ have distinct eigenvalues $\gamma^i$, so they form a basis over $E$.
Put
\[
 a_*=\sum_{i=0}^{s-1}z^i,\qquad w=\sum_{i=0}^{s-1}iz^i,\qquad
 w'=\sum_{j'=0}^{j-1}z^{2^{j'}}.
\]
Write $p-1=\sum_{i=0}^{D_0}d_i s^i$ with $0\le d_i<s$ and set $w_i=z^{d_i}$.
The $D_0+6$ entries $\gamma,z,a_*,w,w',w_0,\ldots,w_{D_0}$ are common to all rows.
For each $x\in L\setminus E$ take a row
$(x,\sigma x,u_x,v_x,\iota_1(x),\iota_2(x),\iota_3(x))$ as in~\cite[Section~4.2]{KWZ2}.
We recall the two properties used below.
For every $b\in E$,
\begin{equation}\label{eq:traceid}
 T\left(\frac1{b-x}\right)\left(1+T\left(\frac{v_x}{b-z}\right)\right)
 =T\left(\frac{u_x}{b-z}\right).
\end{equation}
The triples $\iota(x)$ are distinct, and distinct entries $u,v$ in any one of the last three columns satisfy $T((u-v)^2)\ne0$.
The trace construction there works for every $x\notin E$, counting each conjugate $s/[E(x):E]$ times.
The set constructed there for each of the last three columns has size at least $|L|^{1/3}$ since $p>s^{10}$, so the construction applies to the whole of $L\setminus E$.

\begin{lemma}\label{lem:arithinner}
Suppose that a sufficiently large finite field $L_0$ has an automorphism $\sigma_0$, corresponding common entries and rows beginning with $(x,\sigma_0x)$ for $x\in X_0$, where $|X_0|\ge |L_0|^{9/10}$.
Require a map to the field of a table above to satisfy the field conditions, match each common entry, send each row to a row, and satisfy $\widehat{\sigma_0y}=\sigma\widehat y$ for each $y\in L_0$.
If these conditions are consistent up to a sufficiently large constant depending only on $D_0$, then $|L_0|^k$ is admissible and $|X_0|\le |L_0|-\operatorname{char}L_0$.
\end{lemma}

\begin{proof}
Write $E_0=\operatorname{Fix}(\sigma_0)$, $h=|E_0|$, $p=\operatorname{char}L_0$ and $r_0=[L_0:E_0]$.
Any failure of an identity involving a bounded number of operations would persist in a table by including the calculations, all nonzero denominators and the final inequality.
For instance, repeated addition of $1$ gives $p>2^{12}$, since this holds in every table.

The equation $\sigma_0 y-y=1$ has no solution. In a table the two sides have traces $0$ and $s\ne0$, respectively.
In $L_0$ the image of $y\mapsto\sigma_0y-y$ is the kernel of the trace to $E_0$. Indeed the trace vanishes on this image, and both spaces have dimension $r_0-1$ by Lemma~\ref{lem:arithff} and the definition of $E_0$.
Hence the trace of $1$ is nonzero, so $p\nmid r_0$ and $T_0=\operatorname{Tr}_{L_0/E_0}/r_0$ is defined.
We use the following facts from~\cite[Section~3.1]{KWZ2}.
The eigenvalues in $E_0^\times$ form a group $\Lambda$ of order $s\mid r_0$, with one-dimensional eigenspaces.
For $\mu\in\Lambda$ the projection $P_\mu(x)$ is the unique $v$ satisfying
$\sigma_0v=\mu v$ and $x-v=\sigma_0 y-\mu y$ for some $y$. In particular $P_1=T_0$.
Including $\sigma_0\mu=\mu$, a nonzero eigenvector and these equations therefore preserves each specified eigenvalue and projection in an assignment.

Use the table letters for the corresponding entries in $L_0$.
Thus $\sigma_0 z=\gamma z$, $z\ne0$, $\gamma\in\Lambda\setminus\{1\}$, and $P_\mu(a_*)\ne0$.
Set $\varrho(\mu)=P_\mu(w)/P_\mu(a_*)$ and $\kappa(\mu)=P_\mu(w')/P_\mu(a_*)$.
The table identities give $\varrho(1)=0$ and $\varrho(\gamma\mu)=\varrho(\mu)+1$ for $\mu\ne\gamma^{-1}$.
On an orbit missing $1$, summing gives $\operatorname{ord}(\gamma)\cdot1=0$, impossible since $\operatorname{ord}(\gamma)\mid h-1$.
Hence $\Lambda=\langle\gamma\rangle$, $\varrho(\gamma^i)=i\cdot1$ for $0\le i<s$, and $\bar s=\varrho(\gamma^{-1})+1=s\cdot1$.

In each table the map $(\mu_i)_{i<D_0}\mapsto\sum_{i<D_0}\bar s^i\varrho(\mu_i)$ on $\Lambda^{D_0}$ is injective by uniqueness of base-$s$ expansions and the lower bound on the characteristic.
Checking any two tuples gives injectivity in $L_0$, so $p\ge s^{D_0}$ as all values lie in the prime field.
Also $\kappa(\gamma)=1$.
Whenever $\kappa(\mu)=1$, the table gives $\kappa(\mu^2)=1$ if $\varrho(\mu^2)=2\varrho(\mu)$, and $\mu^2=1$ otherwise.
Starting at $i=1$, double $i$ while $2i<s$. Thus $\kappa(\gamma^i)=1$ at each step. At the last step $s\le2i<2s$, so $\varrho(\gamma^{2i})=2\varrho(\gamma^i)-\bar s\ne2\varrho(\gamma^i)$. Hence $s\mid2i$ and $s=2i$ is a power of two.

Each $w_i$ is nonzero with $\sigma_0(w_i)/w_i\in E_0$, so $w_i=c_i z^{e_i}$ with $c_i\in E_0^\times$ and $0\le e_i<s$.
Some $e_i>0$, since no table fixes all $w_i$ under $\sigma$.
Put $c=z^s\in E_0$. For $b\in E_0^\times$, expanding $z/(b-z)=\sum_{j=1}^s b^{s-j}z^j/(b^s-c)$ gives
\[
 P(b):=T_0\left(\frac z{b-z}\right)=\frac c{b^s-c},\qquad
 V_i(b):=\frac{T_0(w_i z/(b-z))}{P(b)}=c_i b^{e_i}.
\]
Indeed, the $s$ roots $\gamma^jz$ of $Z^s-c$ lie outside $E_0$, and $T_0(z^j)=0$ unless $s\mid j$, by invariance under $\sigma_0$.
Thus
\[
 S(b):=\frac{1+1/P(b)}{1+1/P(1)}=b^s,\qquad
 \prod_{i=0}^{D_0}S^{\circ i}\bigl(V_i(b)/V_i(1)\bigr)=1,
\]
where $S^{\circ i}$ means $i$ iterations, starting with the identity for $i=0$.
For the product, test that $b$ is fixed and nonzero, and include the displayed calculations using $P_1$ for each trace.
In any assigned table of characteristic $p'$ the exponent is $p'-1$ by its digits, proving the identity.
Hence $h-1$ divides $\sum_i e_i s^i$, a positive integer less than $s^{D_0+1}$.
Since $h\le s^{D_0+1}<p^2$, we get $h=p$, so $s\mid p-1$ and $s^{D_0}<p<s^{D_0+1}$ as both endpoints are composite.

To conclude, checking a row shows $X_0\cap E_0=\varnothing$.
Checking two rows and a projection gives the two properties of the last three columns.
Checking a row, a fixed $b$ and three projections gives~\eqref{eq:traceid} over $L_0/E_0$.
Thus the rank and interpolation arguments in~\cite[proof of Lemma~3.2]{KWZ2} apply, since $h>2^{12}$ and $|X_0|\ge |L_0|^{9/10}$.
The rank bound on the largest of the last three columns gives $h>2r_0$. Interpolating~\eqref{eq:traceid} then gives $[E_0(x):E_0]\le s$ for every $x\in X_0$.
If $s<r_0$, then $s\le r_0/2$. The subfields of degrees at most $r_0/2$ contain at most $\sum_{i\le r_0/2,\ i\ge1}h^i\le2h^{r_0/2}<|X_0|$ elements in total. Hence $s=r_0$.
Now $|L_0|=p^s<s^{(D_0+1)s}$ forces $s$ sufficiently large.
Each projection uses two witnesses and the product takes $D_0(D_0+1)/2$ iterations, so each test uses boundedly many conditions in terms of $D_0$.
The orbit sum and repeated doubling took place in $L_0$ after checking the individual relations.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:model} for the first class}

For each admissible $q$ take $K=\mathbb F_q$ over $L=\mathbb F_m$ and any generator $\phi$ of its Galois group.
Use the $117$ polynomials $\mathbf f$ of~\cite[Lemma~6.1]{KWZ2}, increasing the lower cutoff on $j$ to meet their characteristic requirement.
Select all affine points $P\in K^2$ at a common value of $\sum_{j=0}^{k-1}\mathbf f((\phi^{i+j}P)_{0\le i<k})$, applying $\phi$ entrywise.
This value lies in $L^{117}$ by cyclic symmetry. The largest number $A(q)$ of selected points over all values and generators is at least $q^2/m^{117}$ by averaging.

For each slope $\omega\in K\setminus L$, select all lines $y=\omega x+b$ for which the vector
\[
 \bigl(\operatorname{Tr}_{K/L}(b\omega^i)\bigr)_{0\le i<k}
\]
begins with the common entries of one fixed table followed by any row of that table, then zeros up to coordinate $118$ inclusive, counting from one.
The last $k-118$ entries are arbitrary.
The vector determines $b$ bijectively by trace duality, since $k$ is prime and the powers of $\omega$ form a basis.
Thus every such model has $B(q)=(q-m)(m-p)m^{k-118}\sim q^{1+\nu}$ lines.
Take all these models for $\mathcal M_1$.

Under the hypotheses of (ii), apply~\cite[Sections~7.1--7.3]{KWZ2}.
These arguments require only a common polynomial value for points, slopes outside $L$ and a common first trace coordinate for lines, here $\gamma$.
They work for any generator $\phi$, since for $z\notin L$ the $k$ conjugates $\phi^i z$ are distinct, giving the same invertible Vandermonde matrix, and their sum is the trace.
They give $q=m^k$, both geometric bounds in (ii), and coordinates in which the marked objects satisfy these same requirements over $R/L_0$, with $|L_0|=m$ and some generator $\phi_0$.
They also allow us to impose the coordinate change and $\widehat{\phi_0y}=\phi\widehat y$ for each $y$, retaining any prescribed constant level of consistency by taking $b_0$ sufficiently large.

As in~\cite[Section~7.4]{KWZ2}, the vector for one marked line is computed by a bounded number of field operations and automorphism values, since $k$ is fixed.
Checking two lines shows agreement of the common entries and zeros, and of the rows whenever their first entries agree.
If $X_0$ is the set of first entries, trace duality gives
\[
 q^{1+\beta_0}\le|\mathcal L|\le(q-m)m^{k-118}|X_0|,
 \qquad |X_0|\ge m^{1-1/(20k)}>m^{9/10}.
\]
Write $\psi(x)$ for the second entry at $x\in X_0$.
It is injective by checking two rows.
Every $y\in L_0$ is $(u-v)/(w-z')$ for $u,v,w,z'\in X_0$, $w\ne z'$, by a collision of $(u,w)\mapsto u-yw$ since $|X_0|^2>m$.
Define $\sigma_0y$ by applying $\psi$ to the four entries of this quotient.
In an assignment containing the four rows and the calculations, its image equals $\sigma\widehat y$.
Comparing two representations therefore proves uniqueness, and comparing three proves the addition and multiplication laws.
This gives an automorphism fixing $1$ and extending $\psi$.
Each requested condition in Lemma~\ref{lem:arithinner} now needs only boundedly many conditions, using one marked line per row and requiring the elements of $L_0$ used to be fixed by $\phi_0$.
The lemma gives admissibility and $|X_0|\le m-p$, hence $|\mathcal L|\le B(q)$ and $|\mathcal P|\le A(q)$.

Finally, in the model attaining $A(q)$ the average number of selected points per selected line is at least
$(A(q)/q)(1-q^{3/2}/\sqrt{A(q)B(q)})>q^{\beta_0}+1$
by Lemma~\ref{lem:incidence} and $\nu>\max\{\beta_0,1/2\}$.
The identity assignment satisfies all conditions.
Applying (ii) and summing over the $q$ vertical lines gives $A(q)\le q(C_0m^{k-117}+1)=O(q^{1+\nu})$.\hfill$\square$

\section{Two forbidden graphs}\label{sec:forbid}

For $i=1,2$ we construct $H_i$ and then $F_i$ from $\mathcal M_i$, writing $F=F_1$ and $J=F_2$.
We use the construction in~\cite[Sections~8--10 and~12.1]{KWZ2} with three changes.
We allow a forest on the roots, require distinct images only for certain neighbors, and retain the edges that force these distinctions.
Call the two vertex classes points and lines. Incidence means adjacency. All new vertices are distinct unless identified explicitly.

The frame consists of four distinct lines $A,B,C,D_*$, a point $v$ on $A,B,C$ and a point $o$ on $B,D_*$.
Other points on these lines are indices, with a distinguished index $a_0$ on $A$.
An observation $D(a,x)=c$ adds a line through indices $a,x,c$ on $A,B,C$, respectively.
We call $c$ the color. For $Q(a,x)=c$ the color lies on $D_*$ instead.
In a drawing, normalize the frame as in~\cite[(8.1)]{KWZ2}.
Scale the forms of $A,B$ to sum to the form of $C$ and take coordinates $[D_*:A:A+B]$.
This works since $A,B,C$ have distinct images through $v$, and $D_*$ differs from $B$ at $o$, so misses $v$.
Thus $v=[1:0:0]$, $o=[0:1:1]$, and for $D(a,x)=c$ the images
$[X_a:0:1],[X_x:1:1],[d_c:1:0]$ give $X_x=X_a+d_c$.

As in~\cite[Section~9.1]{KWZ2}, a test has five kinds of labeled objects, namely variables, comparisons, leaves, point roots and line roots. We allow at most $K_0$ of each kind, where $K_0$ is a sufficiently large constant depending only on $b_0$. We justify this bound in Section~\ref{sec:coord}. Label the objects of each kind consecutively from zero.
Variables are distinct indices on $B$.
Each comparison requires $X_y-X_x=X_{y'}-X_{x'}$ or $X_y/X_x=X_{y'}/X_{x'}$ for four variables, allowing repetitions.
A leaf consists of a main observation $D(a,x)=c$ and its companion $D(a_0,x')=c$, using private $a,c$ and two variables distinct across all leaf positions.
Each point root lies on the main lines of one or more leaves, each leaf having at most one point root.
The point roots and line roots induce a forest, each line root having degree one, two or three.

A test is feasible here if it admits an incidence-preserving map to a model in $\mathcal M_i$ or its dual respecting the classes and satisfying the comparisons.
Require local injectivity on the subgraph consisting of the edges at $A,B,C$, the edge $oD_*$ and the edges between roots.
This ensures distinct nonzero variable abscissae.
List all infeasible labeled tests once in any fixed order. The list is finite and nonempty, since $X_y-X_x=X_z-X_x$ fails when $y,z$ are distinct variables.

To define $H_i$, apply the construction of~\cite[Sections~9.2 and~10.2--10.4]{KWZ2} to this list, keeping the prescribed forest in each test.
We recall how it encodes the comparisons.
A position $(a,c)$ uses private indices on $A,C$ and has value $X_a+d_c$. An explicit position includes $D(a,x)=c$ and hence has value $X_x$. An implicit one omits this observation.
A word from $(a,c)$ to $(a',c')$ follows a path of $999$ steps from $(a,a')$ to $(c,c')$, alternating between pairs on $A$ and pairs on $C$, with new internal pairs.
In a step between $(p,p')$ on $A$ and $(q,q')$ on $C$, use $D(p,z)=q$, $D(p',z')=q'$ and observations of one type on
\[
 (i_1,z,w_1),\quad(i_1,t,w_2),\quad(i_2,t,w_3),\quad(i_2,z',w_4).
\]
The four colors $w_1,\ldots,w_4$ are new and distinct, and are shared by all uses of the word. Each step has fresh $i_1,i_2,z,t,z'$ and witnesses.
A chain inserts three new pairs of implicit positions between two ordered pairs of positions.
Each of the four links uses a fresh word from the first position to the second in each of its two pairs.
Each comparison uses four separate implicit arguments, even for repeated variables.
To compare $(x,y)$ and $(x',y')$, take a common pair $(r,s)$ of implicit positions.
For each of the two pairs $(u,v)$, take new implicit positions $z,z'$ and use chains of the required type to link $(u,z)$ to $(r,z')$ and $(v,z)$ to $(s,z')$.
As in~\cite[Section~10.4]{KWZ2}, first add to every listed test a fresh variable compared to itself in all four places. Use a common frame and $a_0$ and give each variable its own explicit position.
For a list of length $d$, take positions $s_0,\ldots,s_d$, with explicit ends on distinct indices of $B$ and all other positions implicit.
Use one more explicit position on a fresh index of $B$, common to all comparisons. For each argument in test $j$ add the six chains of~\cite[Section~10.3]{KWZ2} with its variable, $s_{j-1},s_j$ and this common position.
Each implicit position has a final word of type $Q$ to a new explicit position.

Use $R_0,R_1$ of~\cite[Section~12.1]{KWZ2}.
In $R_0$ put $x_j,y_j$ on $A'$ for even $j$ and on $B'$ for odd $j$, with indices modulo $\ell=2k$, and put $z_1,\ldots,z_\ell$ on $C'$.
For $1\le j\le\ell$ add a transversal through each of $(x_{j-1},x_j,z_j)$ and $(y_{j-1},y_j,z_j)$, omitting only the first at $j=\ell$.
The terminals are $x_0,x_{\ell-1},z_\ell$ in that order.
In $R_1(P_1,P_2,P_3)$, three copies of $R_0$ have terminals $(P_j,u,w)$ for $1\le j\le3$, sharing only $u,w$.

Figure~\ref{fig:step} illustrates how the last step differs from the others, with $i$ as the step index.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=0.86cm,pt/.style={circle,fill=linkblue,inner sep=2pt},ln/.style={draw=leafgreen,fill=leafgreen!20,minimum size=6pt,inner sep=0pt}]
\foreach \s in {0,6.6}{
 \draw[thick] (\s+2,0)--(\s+3.1,0)--(\s+4.25,0.85) (\s+3.1,0)--(\s+4.25,-0.85);
 \node[ln] at (\s+3.1,0){};
}
\draw[thick] (0,0.85)--(1,0)--(2,0) (0,-0.85)--(1,0);
\node[ln] at (1,0){};
\foreach \x/\y/\z in {0/0.85/x_{i-1},0/-0.85/x_i,4.25/0.85/y_{i-1},4.25/-0.85/y_i,6.6/0.85/x_{\ell-1},6.6/-0.85/x_0,10.85/0.85/y_{\ell-1},10.85/-0.85/y_0}{
 \node[pt,label=above:$\z$] at (\x,\y){};
}
\node[pt,label=above:$z_i$] at (2,0){};
\node[pt,label=above:$z_\ell$] at (8.6,0){};
\node at (2.1,-1.55){$1\le i<\ell$};
\node at (8.7,-1.55){$i=\ell$};
\end{tikzpicture}
\caption{In $R_0$ circles represent points and squares represent transversals.
The three base lines and their incidences are omitted.}
\label{fig:step}
\end{figure}

Keep all vertices of $H_i$ and just the edges on which we required local injectivity.
For each observation line $j$ and for $j=D_*$, give $j$ two new neighbors $u_j,v_j$.
For each deleted edge $Pj$ attach $R_1(P,u_j,v_j)$ with new internal vertices.
The resulting graph $F_i$ is bipartite and connected, since each replacement reconnects its ends, each observation meets the frame and each root component meets a leaf.
The $y_j$ and their transversals give a cycle.

\begin{lemma}\label{lem:lifts}
No locally injective homomorphism maps $F_i$ to the incidence graph of a model in $\mathcal M_i$.
Every lift of such a model is therefore $F_i$-free.
\end{lemma}

\begin{proof}
Suppose such a map exists, dualizing if necessary.
In $R_0$ every transversal meets the three base lines in distinct images and differs from each of them by local injectivity.
If two bases agreed, the transversal would meet that line twice. Every point belongs to a transversal, so its image cannot lie on a second base either.
These are the only distinctions used in the linear proof of~\cite[Lemma~12.1]{KWZ2}, which gives three distinct collinear terminal images.
Hence every deleted $Pj$ is recovered, since $u_j,v_j$ have distinct images determining the image of $j$.

Normalize the frame. For $Q(a,x)=c$ write $c=[0:Y_c:Z_c]$ in the image.
If $c=o$, the observation line is $B$, which misses $a$.
If $c=A\cap D_*$ then $a=c$ at every occurrence, since otherwise the line is $A$, which misses $x$.
This is impossible since each such color occurs with $999$ distinct first indices on $A$ in one word path.
Thus $Y_c\ne0$ and $Y_c\ne Z_c$, giving $X_x=X_a u_c$ with $u_c=(Y_c-Z_c)/Y_c\ne0$.

The calculations of~\cite[Sections~9.2 and~10.2--10.4]{KWZ2} now apply.
For colors $w_1,\ldots,w_4$, each step adds $d_{w_2}-d_{w_1}+d_{w_4}-d_{w_3}$ or multiplies by $u_{w_2}u_{w_4}/(u_{w_1}u_{w_3})$.
Alternating the signs of the $999$ equations cancels all internal coordinates, giving the same operation on the endpoint values.
The final words therefore force nonzero values, and chains preserve differences or ratios. Subtracting the two difference equations through $z,z'$ or dividing the two ratio equations shows that $(u,v)$ and $(r,s)$ have the required equal differences or ratios.
Here is why the six chains work. Write $x,y$ for the values of the variable and its argument, $s,s'$ for those of $s_{j-1},s_j$, and $h$ for the value of the extra explicit position.
The four difference chains in~\cite[(10.1)]{KWZ2} give $P=x+s-h$, $R=y+s-h$ and $P',R'$ with $s'$ in place of $s$.
The two ratio chains give $P/P'=R/R'$ by comparison with a common ratio. Hence
\[
 0=PR'-P'R=(x-y)(s'-s).
\]
Thus if $s\ne s'$, each argument in test $j$ has the value of its variable.
The endpoint values differ by local injectivity at $B$, so some consecutive values differ.
All comparisons in that test hold, and the retained edges give the required local injectivity, contradicting infeasibility.
An embedding in a lift would give the excluded map by projection.
\end{proof}

\section{Removing edges while preserving degree bounds}\label{sec:clean}

We treat both forbidden graphs at once.
For each class $Z$ of a bipartite graph choose $i(Z)\in\{1,2\}$ and forbid a copy of $F_{i(Z)}$ with its points in $Z$.
All subgraphs inherit these choices.
As $F_i$ is connected, choosing $i$ twice is equivalent to forbidding $F_i$.

Put $b=10\max\{v(F_1),v(F_2)\}$, $T_*=100b$ and $\Delta_0=N^{1+\eta}$.
For $x,y\in V(G)$ write $\operatorname{codeg}_G(x,y)=|N_G(x)\cap N_G(y)|$ for their codegree.
Let
\[
 S_{T_*}(G)=\sum_{\substack{x\ne y\\\operatorname{codeg}_G(x,y)\ge T_*}}
                   \operatorname{codeg}_G(x,y).
\]
This counts ordered paths of length two with ends of codegree at least $T_*$, using both classes.

\begin{proposition}\label{prop:clean}
Let $k$ be sufficiently large and $n$ sufficiently large in terms of $k,F_1,F_2$.
Let $J_0$ be a bipartite graph satisfying the two restrictions above, with at most $n$ vertices and $\Delta(J_0)\le\Delta_0$.
Assign weights $w_x\ge0$ to its vertices.
If $h\ge N^{1-\eta}$ and $e(J_0)\ge2nh+\sum_x w_x$, then $J_0$ has a subgraph $G$ such that
\[
 e(G)\ge nh/2,\qquad d_G(x)\ge h+w_x\quad(x\in V(G)),\qquad
 S_{T_*}(G)<N^{4-\delta}.
\]
For each class $Z$, $G$ contains no copy of $H_{i(Z)}$ with its points in $Z$.
\end{proposition}

\subsection{Extending triples of vertices}

Fix either class $Z$ as the points and put $i=i(Z)$.
Following~\cite[Section~12.2]{KWZ2}, an ordered triple of distinct points is available for $R_0$ if it extends, in order, to the terminals of a copy of $R_0$ avoiding any prescribed set of at most $4b$ other vertices.
For $R_1$ replace $4b$ by $b$.
Repeated entries always give an unavailable triple.
For each unavailable triple of distinct points fix a blocking set of the allowed size that prevents extension, separately for each order and each graph.
For an available triple take the empty set.

A triple of distinct points $P_1,P_2,P_3$ is available for $R_1$ if, outside any set of at most $b$ other vertices, we can find two further points $u,w$ with all three triples $(P_j,u,w)$ available for $R_0$.
Indeed, embed the three copies in turn, avoiding the other terminals and earlier vertices except $u,w$.
At most $b+v(R_1)<4b$ exclusions are needed at any step.

Delete the internal vertices of the copies of $R_1$ in $F_i$, keeping isolated vertices.
The remaining graph $\mathcal D_i$ is a forest.
The frame lines $A,B,C$ meet at $v$, and $D_*$ meets $B$ at $o$.
Each observation line has only its two private neighbors, and the roots form a separate forest.
Only $A,B,C$ can have degree above three among the lines.

If all ordered triples of distinct points of $S\subseteq Z$ are available for $R_1$ in a graph $G$ satisfying the restrictions, then for every set $L$ of lines,
\begin{equation}\label{eq:avail-sparse}
 e_G(S,L)\le b(|S|+|L|).
\end{equation}
Otherwise deleting vertices of degree less than $b$ from $G[S,L]$ leaves a nonempty graph of minimum degree at least $b$.
Embed $\mathcal D_i$ greedily with its points in $S$, then attach the copies of $R_1$ successively in $G$.
Fewer than $b$ vertices are already used at each step, so this gives the forbidden placement of $F_i$.

Take three independent samples from a distribution on the points assigning each point probability less than $1/(8b)$.
If the probability of unavailability for $R_0$ is less than $1/16$, discard first entries with conditional failure probability above $1/4$.
The remaining mass exceeds $3/4$.
For any three distinct remaining points, two further samples from the original distribution fail for at least one of the three first entries with probability at most $3/4$, and meet any $b$ exclusions with probability less than $1/4$.
Thus all ordered triples of distinct remaining points are available for $R_1$.

In particular, sample the point of a uniformly chosen incidence among $W_0$ distinct incidences involving at most $W_0/(8b)$ points and at most $W_0/(8b)$ lines, each point occurring fewer than $W_0/(8b)$ times.
Three independent choices give an unavailable triple for $R_0$ with probability at least $1/16$.
Otherwise the remaining points account for more than $3W_0/4$ incidences, contradicting~\eqref{eq:avail-sparse}.

\subsection{Paths whose ends have many common neighbors}

\begin{lemma}\label{lem:clean-moments}
For every bipartite graph $G$ satisfying both restrictions, either class $Z$ and $j=2,3$,
\[
 \sum_{\substack{(z_1,\ldots,z_j)\in Z^j\\z_1,\ldots,z_j\ \mathrm{distinct}}}
 \left|\bigcap_{r=1}^j N_G(z_r)\right|^3\le C_3 D_3,
 \qquad D_3=\sum_{x\in V(G)}d_G(x)^3,
\]
where $C_3$ depends only on $k,F_1,F_2$.
\end{lemma}

\begin{proof}
We verify the change needed in~\cite[Lemma~12.3]{KWZ2}.
Write $a_U,a_V$ for the numbers of common neighbors of ordered triples $U,V$ of distinct points and distinct lines, respectively.
Fix $V$ with common neighborhood $S$ of size $t$, and put $q_0=4b+2\ell+11$.
For large $t$, at least $t^3/16$ triples in $S^3$ are unavailable for $R_0$ or have fewer than $q_0$ common neighbors.

Indeed, otherwise the sampling argument leaves $S'\subseteq S$ of size greater than $3t/4$ with all ordered triples of distinct points available for $R_1$.
At least $(|S'|^3-t^3/16)/6>t^3/100$ unordered triples there have at least $q_0$ common neighbors.
Deleting points in fewer than $t^2/100$ remaining triples leaves a nonempty set $S''$ of size tending to infinity.
Map $A,B,C$ to $V$ and their point neighbors to distinct members of $S''$, using one image for $v$.
After removing $A,B,C$ the only nontrivial component with an already placed point contains $o$.
Start there at $o$ and in every other nontrivial component at a new point.
At the parent point of each new line choose one of the remaining triples avoiding all other used points, which exclude at most $bt$ choices.
Use a fresh common line and at most two further points of the triple for its children.
Place the isolated points and extend $\mathcal D_i$ to $F_i$ as above, a contradiction.

The rest of the triple count in~\cite[Lemma~12.3]{KWZ2} applies unchanged.
At least $t^3/64$ ordered triples $U$ of distinct points in $S$ have $a_U<q_0$ or a blocking set meeting $V$.
Otherwise, after excluding at most $3t^2$ repetitions, $\Omega(t^3)$ unavailable triples have $a_U\ge q_0$ and blocking sets disjoint from $V$.
Color vertices independently with four colors, requiring the three positions to have the first three colors in order and their blocking sets the fourth.
A positive fraction survives for some coloring.
By convexity some $\ell$-set of first entries occurs with $\Omega(t^2)$ pairs of last entries, and similarly some $\ell$-set of second entries allows $\Omega(t)$ third entries.
This gives a product of three $\ell$-sets of surviving triples.
Use $V$ as the bases of $R_0$ and the three sets for their points.
The $2\ell-1$ transversals can be chosen successively among at least $q_0$ lines each, avoiding the bases and the blocking set of the terminal triple, a contradiction.

We have $\sum_Ua_U+\sum_Va_V\le D_3$.
For fixed $U$ the two alternatives above allow at most $q_0^2a_U$ and $3\cdot4b\,a_U^2$ choices of $V$, respectively.
Sum over $V$ and interchange the classes, using the graph prescribed on the new point side.
The bounded codegrees contribute $O(D_3)$, so Cauchy--Schwarz gives
\[
 M_3:=\sum_Ua_U^3+\sum_Va_V^3
 =O(D_3+\sqrt{D_3M_3}),\qquad\text{so }M_3=O(D_3).
\]
For ordered distinct points $x,y$, writing $(z)_r=z(z-1)\cdots(z-r+1)$, double counting gives
$\sum_{x\ne y}(\operatorname{codeg}_G(x,y))_3=\sum_V(a_V)_2\le M_3$.
Use $z^3\le5((z)_3+z)$ for nonnegative integers and $\sum_{x\ne y}\operatorname{codeg}_G(x,y)\le D_3$.
The same argument applies to line pairs.
\end{proof}

\begin{lemma}\label{lem:clean-numerical}
For $k$ sufficiently large and then $n$ sufficiently large, every bipartite graph $G$ on at most $n$ vertices satisfying the two restrictions and $\Delta(G)\le\Delta_0$ has $S_{T_*}(G)<N^{4-\delta}$.
\end{lemma}

\begin{proof}
We use the proof of~\cite[Proposition~12.2]{KWZ2}.
There all incidences are replaced, so we check the uses of this assumption and the change from codegree $2$ to $T_*$.
References to Sections~12--15 and their numbered equations in this proof are to~\cite{KWZ2}.
Availability always refers to $G$, even when degrees are counted in a subgraph.

If the conclusion fails, take $k\to\infty$, choosing counterexamples at orders so large that $2^b+C_3=N^{o(1)}$, as in Section~13.1.
Since $\eta,\delta\to0$, we have
\[
 N^{4-\delta}\le S_{T_*}(G)\le n\Delta_0^2=N^{4+o(1)}.
\]
On one side some interval $[d,2d)$, $d=2^jT_*$ with $j\ge0$, accounts for $N^{4+o(1)}$ ordered paths.
Pass to subsequences to write $d=N^{r+o(1)}$ and similarly for the other polynomially bounded counts.
We call $r$ the exponent of $d$.

The pairing argument in Section~12.3 uses only $R_0$.
A step $(x,y,z,j)$ consists of three points on three respective bases and a line $j$ through the three points.
Require unavailability for $R_0$ in the given order, or in all six orders if the roles may be permuted.
Choose distinct bases outside the relevant blocking sets, all different from $j$.
Color all vertices independently and uniformly with eight colors. Require seven prescribed distinct colors on the step and its bases, and the eighth on the blocking sets with $j$ removed.
Some coloring retains at least a fraction $8^{-7-24b}=N^{-o(1)}$ of the choices.
On fixed bases, pair steps $(x,y,z,j),(x',y',z,j')$ with $x\ne x'$, $y\ne y'$ and $j\ne j'$.
Each ordered pair gives a separate edge between $(x,x')$ and $(y,y')$ labeled by $z,j,j'$, and each vertex carries its two entries as labels.
A closed walk of length $\ell$ with disjoint labels as in~\cite[Lemma~8.2]{KWZ2} gives $R_0$ by omitting the first witness of its closing edge.
This is the only possible member of the terminal triple's blocking set on the walk and cannot recur.
When witnesses are chosen later, the entire blocking set is excluded.
For $M$ bounded by a power of $N$, $\ell^2M^{2/\ell}=N^{o(1)}$, so the bounds by fixed negative powers of $N$ on the label fractions in Sections~13--15 still suffice.

The second sampling argument, in Section~13.1, also uses only the extension criterion.
Join $N^{u+o(1)}$ points to a family of ordered pairs using triples available for $R_0$.
Suppose the density is at least $N^{-\theta-o(1)}$, $u>3\theta\ge0$, and each point occurs in at most a fraction $N^{-u+o(1)}$ of the pairs.
Three independent uniform pairs have at least $N^{u-3\theta-o(1)}$ common neighbors in expectation by convexity.
For any triple of distinct points unavailable for $R_1$, some $b$ vertices meet all pairs adjacent to that triple.
The expected number of such triples among the common neighbors is therefore at most $N^{3u+o(1)}(bN^{-u+o(1)})^3=N^{o(1)}$.
Maximizing the difference of the counts and removing one point per unavailable triple leaves at least $N^{u-3\theta-o(1)}$ points adjacent to one pair, with all ordered distinct triples available for $R_1$.

For $r<1/3$ call the ends of the selected paths lines. Section~13.2 selects lines $j$ with $W_j=N^{2+o(1)}$ incidences $(A,x)$ where $A\ne j$, $x$ lies on $j$ and $\operatorname{codeg}_G(j,A)\in[d,2d)$.
Indeed $\sum_j W_j=N^{4+o(1)}$ and $W_j\le\Delta_0^2$.
The number of points and each point multiplicity are at most $\Delta_0$, and at most $W_j/d\le W_j/(100b)$ lines $A$ occur.
The first sampling argument thus gives failure probability at least $1/16$ in the given order.
For $r=0$ we may also require all three point pairs to have codegree at most $N^{1/10}$.
If $N^{4+o(1)}$ opposite-side paths have codegree above $N^{1/10}$ along a subsequence, some interval there has positive exponent and lower endpoint above $T_*$.
Otherwise the number of these paths is at most $N^{4-\gamma}$ for some fixed $\gamma>0$, and each allows at most $N^{4+o(1)}$ completions by the third point and three bases. This costs $o(\sum_jW_j^3)$, as required in Section~13.2. The arguments for $r>0$ do not use the case $r=0$.

For $0<r<1/3$ the pairing may permute the roles.
If a positive fraction of triples are available in some order, symmetry gives some $j$ with a positive fraction available in the given order.
Discard points of multiplicity below $N^{1-\omega}$, taking $\omega\to0$ slowly enough to lose $o(W_j)$ incidences.
As each point has probability at most $N^{-1+o(1)}$, there are $N^{3+o(1)}$ available triples.
Apply the second sampling argument to the square of the remaining support with $u=1$, $\theta=0$.
The resulting points account for $N^{2-o(1)}$ incidences on at most $N^{2-r+o(1)}$ lines, contrary to~\eqref{eq:avail-sparse}.
Thus all six orders may be required to fail.
In either case there are $N^{8+o(1)}$ choices before fixing the bases, since $\sum_jW_j^3=N^{8+o(1)}$.
Repeated entries or bases in the blocking sets cost $O(bN^2\Delta_0^5)=N^{7+o(1)}$ choices by fixing $j$, three points and two bases, or two points and three bases.
For $r=0$, averaging over at most $N^6$ base triples and coloring leaves at least $N^{2-o(1)}$ steps on some bases.
Two specified point entries allow at most $2dN^{1/10}$ steps by first choosing their witness and then its intersection with the third base.
The endpoint argument in Section~13.2 now gives the forbidden walk.

For $0<r<1/3$, Lemma~\ref{lem:clean-moments} bounds the sum of cubed triple codegrees by $N^{5+o(1)}$.
Thus triples of codegree above $N^\omega$ account for at most $N^{5-2\omega+o(1)}$ choices including a witness and at most $N^{8-2\omega+o(1)}$ including the bases.
Take $\omega\to0$ slowly enough to discard these.
For each base triple let $M_0$ count steps and $J_1$ distinct witnesses.
We have $\sum M_0=N^{8+o(1)}$ and $\sum J_1\le N^{8-3r+o(1)}$, since each witness permits at most $W_j/d$ choices per base.
We may simultaneously require $M_0\ge N^{2-\omega'}$ and $J_1\le M_0 N^{-3r+\omega'}$ for some triple, taking $\omega'\to0$ slowly. Indeed, failure of either condition costs at most $N^{8-\omega'+o(1)}$ steps in total.
Coloring and keeping one witness per point triple lose only a factor $N^{o(1)}$. These are the bounds in (13.1). Sections~13.3--13.4 now use only the step counts and the pairing argument.

For $r\ge1/3$ we need the uniform second moment estimate of~\cite[Lemma~14.1]{KWZ2}.
Its upper bound on four-cycles uses Lemma~\ref{lem:clean-moments} with the degrees in the chosen subgraph.
Call the vertices opposite the points rows. In Section~14 the point and row degrees have exponents $h',g'$ and the two class sizes have exponents $g'+c,h'+c$, respectively, where $h',g'>0$, $g'\ge c\ge0$ and $h'\ge3c$.
For the lower bound (14.1), each retained witness gives $N^{h'+g'+o(1)}$ incidences on at most $N^{h'+o(1)}$ rows and $N^{g'+c+o(1)}$ points.
Each row has multiplicity at most $N^{g'+o(1)}$.
Since $g'>0$ and $h'>c\ge0$, both sizes and this multiplicity are less than the incidence count divided by $8b$.
Thus our first sampling argument applies with rows as points of $R_0$.
Both restrictions at the end of Section~14 preserve these inequalities.
For each sequence $\omega\to0$ there is consequently a fixed $\xi_0>0$ such that $\sum_x|N_G(x)\cap U|^2\le N^{2-\xi_0}$ for all sets $U$ on either side of size at most $N^{2/3+\omega}$.

In Section~15.1 the initial interval supplies at least $N^{4+r-o(1)}$ ordered four-cycles, since each path has at least $d-1$ choices for the other middle vertex.
Among all groups defined by the two dyadic codegree intervals, maximize $M_4^{12}/p^5$, where $M_4$ counts ordered four-cycles and $p$ is the smaller upper endpoint.
Writing $M_4=N^{4+\kappa+o(1)}$ and $p=N^{s+o(1)}$ for a maximizing group gives $12\kappa-5s\ge7r$, since only $O((\log N)^2)$ groups occur.
Counting paths and then the second middle vertex gives $\kappa\le s$.
These imply (15.1), in particular $\kappa\ge1/3$.

The retained incidences in Section~15.2 number at most $N^{3+o(1)}$ and still account for $N^{4+\kappa+o(1)}$ cycles with multiplicities within a factor of two.
Each thus gives at least $N^{1+\kappa-o(1)}$ choices of the second point and row.
Both classes of choices and each row multiplicity have size at most $\Delta_0$, so the first sampling argument again applies.
Lemma~\ref{lem:clean-moments} gives the bound used for (15.4).
In Section~15.3 the successive counts of completions, bases and witnesses use only the resulting steps, counting the two completions independently for each shared base before excluding coincidences.

Finally, Section~15.4 reverses the two classes.
In the notation following (15.8), the first block has size $N^{t_0+o(1)}$ and the density of available triples between this block and the pairs of remaining entries is at least $N^{-a'-o(1)}$ in the available case.
Each entry occurs in at most a fraction $N^{-t_0+o(1)}$ of the pairs.
The second sampling argument therefore applies with $u=t_0$, $\theta=a'$.
It gives a set $S$ of at least $N^{t_0-3a'-o(1)}$ points with all ordered distinct triples available for $R_1$.
Each lies on at least $N^f$ of the at most $N^{s+o(1)}$ rows through the common pair.
By (15.7)--(15.8), $f>0$ and $t_0-3a'+f>s$, contradicting~\eqref{eq:avail-sparse}.
For unavailable triples the witnesses are chosen after the walk, with only $O(b)$ exclusions.
The remaining label counts in Sections~15.5 and~15.6 use these estimates and, in the equality case, the uniform second moment bound above.
They give the forbidden walk as in Section~12.3.
This covers all uses of the prescribed graphs in the path argument.
\end{proof}

\subsection{The degree bounds}

\begin{proof}[Proof of Proposition~\ref{prop:clean}]
For a spanning subgraph $Y$ of $J_0$ put $P(Y)=e(Y)-h|V^+(Y)|$, where $V^+(Y)$ consists of the nonisolated vertices.
Choose $Y$ maximizing $P(Y)$.
Removing the edges at one vertex shows that all positive degrees are at least $h$.

Following~\cite[Section~12.4]{KWZ2}, call a pair bad if the entries coincide or have codegree at least $T_*$, and light otherwise.
By Lemma~\ref{lem:clean-numerical} the number of ordered walks of length two with bad ends is
$B_2(Y)=S_{T_*}(Y)+2e(Y)\le2N^{4-\delta}$.
We check the multiplicities in the deletion argument of~\cite[Section~12.4]{KWZ2}, since a light pair now has fewer than $T_*$ common neighbors.

In $Y$ count tuples $(j,x,y,z)$ on both sides with $x,y,z\in N_Y(j)$ and $(x,y,z)$ unavailable for $R_0$.
Put $u=\lceil N^{1-2\eta}\rceil$.
Discard tuples with a bad pair among $x,y,z$ or with at least $u$ lines through one of these points forming bad pairs with $j$.
This costs at most
\[
 3B_2(Y)(\Delta_0+\Delta_0^2/u)=o(nh^3),
\]
since $\delta>10^4\eta$.
Each remaining tuple admits at least $u^3$ ordered choices of distinct bases, one per point, outside its blocking set and light with $j$, since $h-u-4b-2\ge u$.

If $\Omega(nh^3)$ tuples remain along a subsequence, the coloring in the preceding proof and averaging over at most $N^6$ triples of bases leave
$M_0=\Omega(nh^3u^3/N^6)=\Omega(N^{2-9\eta})$ steps on fixed bases.
Two prescribed point entries allow at most $T_*^2$ steps, by choosing the witness and then its intersection with the remaining base.
A prescribed witness allows at most $T_*^3$.
Pairing at $z$ gives at least $M_0^2/\Delta_0$ ordered pairs by Cauchy--Schwarz.
Only $O_{T_*}(M_0)$ have equal witnesses or equal entries in either remaining position.
At a fixed vertex of the resulting multigraph, prescribing one edge label or one entry of the opposite vertex allows only $O_{T_*}(1)$ edges.
Indeed, prescribing $z$ bounds both steps. Any other prescription bounds the choices of one step, each of which fixes $z$ for the other.

There are at most $2\Delta_0^2$ vertices.
Deleting vertices of degree less than half the initial ratio of edges to vertices leaves a nonempty graph of minimum degree $\Omega(M_0^2/\Delta_0^3)=\Omega(N^{1-21\eta})$.
With unit weights, at most three labels per edge or vertex and label fraction at most $N^{-1/4}$, the closed walk lemma~\cite[Lemma~8.2]{KWZ2} applies since
$6\ell^2N^{-1/4}(2\Delta_0^2)^{2/\ell}<1$.
Omitting the first witness of the closing edge again gives a contradiction.

Thus there are $o(nh^3)$ tuples.
In either orientation mark $jx$ if more than $d_Y(j)^2/10$ ordered pairs $(y,z)$ give such a tuple.
Removing every marked edge costs $o(nh)$ edges, leaving $Y'$ with $P(Y')\ge P(Y)-o(nh)$.
Every ordered triple of distinct neighbors of $j$ in $Y'$ is available for $R_1$ in $Y$.
Indeed, two independent uniform samples from $N_Y(j)$ fail for some first entry or meet the excluded set with probability at most $3/10+2b/h<1$.

Choose a spanning subgraph $G$ of $Y'$ maximizing $P(G)-\sum_{x\in V^+(G)}w_x$ and omit its isolates.
Removing the edges at $x$ gives $d_G(x)\ge h+w_x$ by maximality, and
\[
 e(G)\ge P(Y')-\sum_x w_x
 \ge e(J_0)-nh-\sum_x w_x-o(nh)\ge nh/2.
\]
A copy of $H_i$ with points in the class prescribed $i$ would give a copy of $F_i$ in the same placement.
Keep the required incidences, choose two new neighbors per observation line and for $D_*$, all distinct and outside the copy, and attach the copies of $R_1$ successively in $Y$.
This is possible since $h>8b$ and all the required triples are available.
Finally $S_{T_*}(G)\le S_{T_*}(Y)$.
\end{proof}

\section{Recovering coordinates on a large part of a graph}\label{sec:coord}

\begin{proposition}\label{prop:coord}
Let $G$ be a bipartite graph of order at most $n$, with $n$ sufficiently large, $h\ge N^{1-\eta}$, $e(G)\ge nh/2$, degrees in $[h,\Delta_0]$ and $S_{T_*}(G)<N^{4-\delta}$.
Fix either class $Z$ and $i\in\{1,2\}$, and suppose $G$ contains no copy of $H_i$ with points in $Z$.
There is a set $S\subseteq Z$ of size at least $N^{1.975}$ such that, with
$T=\{z\in V(G)\setminus Z:d_G(z,S)\ge N^{0.4}\}$, the following hold.
\begin{enumerate}
\item There is a drawing $(x_z)_{z\in S\cup T}$ of $G[S,T]$ over a field $R$ of order $n^{0.49}\le q\le n^{0.51}$.
In one orientation, the field conditions and the conditions marking the distinct images are consistent with $\mathcal M_i$ up to $b_0$ conditions.
\item Each of $S,T$ has at least $hq/2$ distinct images and contains a vertex with at least $h/2$ neighbors in the other set.
\item For every drawing $(v_z)$ of $G$ over a finite field $R'$, there are a field embedding $\varphi:R\to R'$ and a matrix $U\in\GL_3(R')$ such that $\varphi(x_z)\sim_{\rm pr}Uv_z$ for all $z\in S$.
\end{enumerate}
\end{proposition}

\subsection{Two partial Latin squares}

Take $Z$ as the points and put $\eps=10^{-15}$.
We give the modifications to~\cite[Lemma~8.1]{KWZ2} for the threshold $T_*$.
In each table $D,Q$, the rows are indexed by points on $A$ and the columns by points on $B$.
The filled cells are observations, with colors on $C,D_*$, respectively.
A partial Latin square has no repeated color in a row or column.
We view the filled cells as the edges of a properly edge-colored bipartite graph.

As above, $B_2(G)=S_{T_*}(G)+2e(G)\le2N^{4-\delta}$.
At most $B_2(G)/N^{1-\delta/2}$ incidences $aj$ have more than $N^{1-\delta/2}$ points on $j$ forming a bad pair with $a$.
Consider walks $(v,A,a,j)$ with $(v,a),(A,j)$ light, $aj$ outside these incidences and $v$ off $j$.
For the last restriction, fixing $vj$ and $A$ leaves fewer than $T_*$ choices for $a$.
Thus the number of walks is at least
\[
 e(G)h^2-2B_2(G)\Delta_0-B_2(G)\Delta_0^2/N^{1-\delta/2}
 -T_*e(G)\Delta_0\ge N^{5-4\eta}.
\]

Let $w(v,j)\le T_*\Delta_0$ count the surviving walks with given ends.
By convexity over at most $N^4$ pairs of ends, $\sum w(v,j)^3\ge N^{7-12\eta}$.
Ordered triples with a repeated intermediate line cost at most $3T_*\sum w(v,j)^2$, since such a line meets $j$ in fewer than $T_*$ points.
Triples with a bad pair of intermediate points cost at most $3B_2(G)N^2\Delta_0T_*^3$.
Choose the pair and $j$, then $v$, the third point on $j$ and the three lines through $v$.
Both losses are $o(N^{7-12\eta})$.

Fix $v,A,B,C$ among at most $N^2\Delta_0^3$ choices supporting $\Omega(N^{2-15\eta})$ tuples $(a,x,c,j)$, where $a,x,c$ lie on their respective bases and on $j$.
Keep one tuple per $j$, losing a factor at most $T_*^3$.
A random three-coloring of the points separates the three index sets at a further cost of at most a factor $27$.
Choose tuples greedily, discarding those agreeing in any two point positions.
Each choice removes at most $3T_*$ tuples by lightness and distinctness of witnesses.
This gives a partial Latin square on at least $N^{2-16\eta}$ witnessing lines.

On each such line mark the points off $A,B,C$ forming light pairs with its three indices.
There are at least $h-3T_*-3N^{1-\delta/2}\ge h/2$ marks per line.
By Cauchy--Schwarz the number of ordered light pairs of these lines with a specified common mark is at least
$(N^{2-16\eta}h/2)^2/N^2-B_2(G)=\Omega(N^{4-34\eta})$.
Fix the second line $D_*$ in $\Omega(N^{2-34\eta})$ choices and take its index on $B$ as $o$.
Keep one mark $z$ for each first line $j$, losing a factor at most $T_*$.
Remove tuples with any index on $D_*$, at most $3T_*\Delta_0$ since $D_*$ is light with each base.
Greedy selection for $(a,x,z)$ now leaves at least $N^{2-35\eta}$ cells admitting both $D(a,x)=c$ and $Q(a,x)=z$.

Discard columns with fewer than $N^{1-38\eta}$ cells, losing at most $N^{2-37\eta}$ cells.
Split each remaining column as equally as possible between $D$ and $Q$, using each witness just once.
At least $N^{1-40\eta}$ columns remain, each of degree at least $N^{1-40\eta}$ in both tables.
The last paragraph of the proof of~\cite[Lemma~8.1]{KWZ2} now applies directly.
It uses only the two properly colored tables, these size and degree bounds, and at most $\Delta_0$ indices per set.
Since $5000\eta<\eps$, there is a common set $V$ of at least $N^{1-\eps}$ columns such that between any two, possibly equal, each table has at least $N^{3-\eps}$ walks of length four with four distinct colors and all indices distinct except possibly the ends.

\subsection{Placing the roots and obtaining a field}

\begin{lemma}\label{lem:labels}
For the two tables just constructed there are a set $W\subseteq V$ of size at least $N^{1-5000\eps}$ and two label functions $D',Q'$ on $W^2$, each taking at most $N^{1+1100000\eps}$ values.
They can be chosen before $a_0$ and satisfy the following properties.
\begin{enumerate}
\item Suppose the leaves and roots of all the listed tests for $\mathcal M_i$ are embedded disjointly apart from the frame and $a_0$, using actual $D$ observations, distinct variables in $W$ and point roots off the frame lines.
If one listed test has equal labels of the corresponding type in each comparison, this embedding extends to a copy of $H_i$ with points in $Z$.
\item In every drawing of $G$, after normalizing the frame, equal $D'$ labels imply equal differences $X_y-X_x$, and equal $Q'$ labels imply equal ratios $X_y/X_x$, for the corresponding ordered pairs $(x,y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Use~\cite[Lemmas~9.1--9.2, Sections~10.1--10.2]{KWZ2}, which require only the preceding table bounds and a fixed bound on the number of exclusions.
They give $W$ as stated and, in each table, a partial labeling $\kappa$ of ordered pairs by matchings with at most $N^{1+250000\eps}$ labels.
For $(x,y)\in W^2$ put
\[
 E_{xy}=\{(\kappa(x,z),\kappa(y,z)):z\in W,\ \text{both labels defined}\}.
\]
The bound on missing pairs in~\cite[Section~10.1]{KWZ2} and the matching property give $|E_{xy}|\ge|W|/2$.
Choose a maximal disjoint family of these sets, with one representative pair for each, and label every pair by a representative whose set meets its own.
This gives at most $2N^{2+500000\eps}/|W|$ labels per table, as required.
Each intersection supplies two chains comparing a pair with its representative.
In any drawing, the three indices of each observation have distinct images by local injectivity, and its witness differs from each incident frame line. Thus the addition and multiplication formulas of Lemma~\ref{lem:lifts} hold.
The chains give (ii) as in~\cite[Section~11.5]{KWZ2}.

For (i) use the proof of~\cite[Lemma~10.1]{KWZ2}.
If the indicated test is number $r$, use the three distinct unused columns $h_*,U_0(h_*),U_1(h_*)$ chosen there. Assign $h_*$ to the extra explicit position, $U_0(h_*)$ to the positions $s_j$ with $j<r$ and $U_1(h_*)$ to those with $j\ge r$. Use the actual variables for the arguments of test $r$.
For each comparison in any other test give its four arguments a common value as in~\cite[Sections~10.3--10.4]{KWZ2}.
A point root here can meet several line roots. Once the forest has been placed, we can ignore the edges between roots while adding the remaining vertices. We only have to avoid the vertices already used.
Reserve $a_0$ and the first index of any table cell witnessed by a line root, at most one index per root by distinctness of the witnesses.
Choose all private indices and word colors avoiding the occupied and reserved indices. All new observations start with private or new indices, so none uses a line root or a leaf witness.
The point roots are off the frame lines, so they cannot coincide with new indices.
The number of exclusions is bounded in terms of $H_i$, as allowed in~\cite[Lemma~9.1]{KWZ2} at each successive choice of a path.
No other part of the completion uses the incidences between roots.
The placement of the frame fixes the required classes throughout.
\end{proof}

Fix $W'\subseteq W$ of size at least $N^{0.999}$.
Among $M_D\ge |W'|N^{1-\eps}$ observations of type $D$ with columns in $W'$, count ordered pairs of distinct observations of the same color.
Cauchy--Schwarz and averaging over the row $a_0$ of the second observation give at least
\[
 (M_D^2/N^{1+\eps}-M_D)/N^{1+\eps}\ge N^{1.99}
\]
candidate leaves $D(a,x)=c=D(a_0,x')$ for some $a_0$.
Each main line $j$ determines the companion line $j'$ since $a_0,c$ determine $x'$.
The main lines thus form a set $\mathcal L_0$ of size at least $N^{1.99}$ disjoint from all companion lines.
A companion may occur in several candidates.

As in~\cite[Section~11.1]{KWZ2}, a neighbor of $j$ is eligible if off the frame lines and light with $a,x,c$.
By construction at most $4T_*+3N^{1-\delta/2}=o(h)$ neighbors are ineligible.
Let $S$ consist of points eligible on at least $N^{0.4}$ main lines, and define $T$ as in Proposition~\ref{prop:coord}.
Counting incidences missing $S$ and then edges from $S$ missing $T$ gives
\[
 \Delta_0|S|\ge (h-o(h))|\mathcal L_0|-N^{2.4},
 \qquad e_G(S,T)\ge h|S|-N^{2.4}.
\]
Hence $|S|\ge N^{1.975}$ and all but $O(N^{2.4}/h)=o(|\mathcal L_0|)$ main lines have at least $3h/4$ eligible neighbors in $S$.
Deleting vertices of degree below $N^{0.8}$ from $G[S,T]$ costs at most $N^{2.8}$ edges, so any remaining fixed root forest can be placed greedily, avoiding boundedly many occupied vertices.
No frame line lies in $T$.

At a fixed point of $S$, prescribing $a,x$ or $c$ leaves at most $T_*$ eligible main lines by lightness.
Prescribing $x'$ or $j'$ fixes $c$, and $j$ fixes the leaf.
Thus at most $6T_*s$ eligible leaves meet any $s$ forbidden vertices in their six entries $a,x,c,x',j,j'$.
We can choose leaves successively with disjoint entries, using a temporary point in $S$ for a leaf without a root.
Assign any remaining variables distinct unused columns in $W$.
Any test placed this way with equal labels in its comparisons is feasible.
Otherwise place the other listed tests' forests and leaves as above and apply Lemma~\ref{lem:labels}(i), contradicting the restriction on $H_i$.

First use $W'=W$.
Following~\cite[Section~11.1]{KWZ2}, a basic comparison is an equality of differences or ratios given by equal labels.
A certificate is a list of such comparisons implying a stated relation in every evaluation at distinct nonzero field elements satisfying that list.
Use one variable per named column, including extra names by tautological comparisons.
Any $10^4$ basic comparisons are feasible together, since they use at most $4\cdot10^4$ variables and no roots or leaves.
In particular, pairs of any given label form a matching by cancellation.
The number of labels per table divided by $|W|$ is at most $N^{1105000\eps}$, as required in~\cite[Section~11.2]{KWZ2}.
We may therefore use the following result.

\begin{lemma}[Kang, Wang, and Zhao~{\cite[Sections~11.2--11.3]{KWZ2}}]\label{lem:symbol}
There are $V_*\subseteq W$ and a finite field $R$ with $N^{0.999}\le|V_*|\le |R|\le N^{1.001}$.
Its elements are equivalence classes of symbols
\[
 (X_j-X_{j'})/(X_p-X_t)\qquad(j,j',p,t\in V_*,\ p\ne t).
\]
Equivalence means equality certified by at most $520$ basic comparisons.
Inequality of inequivalent symbols has the same bound.
With representatives fixed, each field condition has a certificate of at most $1040$ basic comparisons.
\end{lemma}

\subsection{Distinguishing neighbors and counting images}

Now repeat the choice of $a_0,\mathcal L_0,S,T$ with $W'=V_*$, keeping the same labels on $W$.
All leaves then use columns in $V_*$, while certificates can still use all of $W$.
Choose distinct $i_0,i_1\in V_*$ and include them in each test below.
Put $\tau_*=X_{i_1}-X_{i_0}$.
The two observations of a leaf give $X_a-X_{a_0}=X_x-X_{x'}$.
As in~\cite[Section~11.4]{KWZ2}, the coordinate change
\[
 [X:Y:Z]\longmapsto
 \left[\frac{X-(Z-Y)X_{a_0}-YX_{i_0}}{\tau_*}:Y:Z-Y\right]
\]
takes the main line $j$ through $a,x$ to the line represented by
\begin{equation}\label{eq:mainline}
 L_j=\left(-1,\frac{X_x-X_{i_0}}{\tau_*},\frac{X_x-X_{x'}}{\tau_*}\right)^{\mathsf T}.
\end{equation}
Both fractions are symbols, so $L_j$ is defined over $R$.

We explain why $K_0$ can be fixed before constructing the graphs.
Each test below uses at most $2b_0$ field or marking conditions, together with at most five extra point roots and two extra line roots. For each requested line we use at most two extra points, and we need at most four leaves per point.
A pair of leaves determines two vectors by~\eqref{eq:mainline} and their intersection by a cross product. Two such intersections determine a line by one more cross product.
Each cross product uses six products and three differences. Proportionality of nonzero vectors is tested by a zero cross product, and nonzero vectors are checked one coordinate at a time.
Each field operation or check on symbols, including comparison with a fixed representative, uses at most $1040$ basic comparisons by Lemma~\ref{lem:symbol}, with at most four variables each.
Thus the number of objects is bounded in terms of $b_0$ alone, including the two reference indices and certificates of failure.
Choose $K_0$ above this bound and $4\cdot10^4$.
In particular, if a proposed relation fails in $R$, we can include the computations and its failure in one test.

For $P\in S$, attach two leaves with disjoint entries on whose main lines $P$ is eligible.
In any feasible evaluation the main lines meet $B$ in distinct points and neither equals $B$.
Their cross product is nonzero over $R$, since a certificate that it vanishes would contradict the evaluation.
It represents $P$ in the new coordinates.
Two disjoint pairs can be tested at the same point root. Their cross products must be proportional, since a certificate to the contrary would give two different images for that root in one evaluation.
For overlapping pairs compare each with a third disjoint pair.
Write $x_P$ for the normalized vector.
Subsequent tests can check a fresh pair against $x_P$ without including the original leaves.
In particular $L_j^{\mathsf T}x_P=0$ whenever $P$ is eligible on $j$.

For $l\in T$, place two distinct neighbors in $S$ as point roots on $l$ and attach fresh pairs of leaves.
Local injectivity on the root edges forces their images to be distinct, so their cross product is nonzero.
Two pairs sharing a point can be compared using one line root of degree at most three.
Both products represent the same line.
For disjoint pairs use an intermediate pair meeting both.
This defines a normalized vector $x_l$ incident with every required $x_P$, by including $P$ in the defining pair.

For distinct $l,l'\in T$ sharing a neighbor $P\in S$, join both line roots to $P$ and choose two further neighbors of each, all four distinct and different from $P$.
This is possible by the definition of $T$.
Attach fresh leaves at the five point roots.
The two new pairs determine distinct lines by local injectivity at $P$.
Thus $x_l,x_{l'}$ are not proportional.
This proves local injectivity on both sides using only the prescribed root forests.

Given at most $2b_0$ field and marking conditions in total, take one preimage per requested image and two new distinct neighbors in $S$ per requested line, avoiding all other chosen points.
Attach fresh leaves and evaluate the fixed representatives in a single feasible test.
Extend the map arbitrarily to unused elements of $R$.
The two changes of coordinates act by one matrix on points and its inverse transpose on lines, with the roles reversed in the dual plane.
If each orientation failed on some sublist of size at most $b_0$, their union would fail in both, a contradiction.
The field size bounds in Lemma~\ref{lem:symbol} now give (i).

For (ii), let $m_S,m_T$ count the distinct images of $S,T$, respectively.
The vectors $L_j$ represent pairwise distinct lines.
Their first entries fix the scalar, and equality in the next two entries forces the same $x$ and then the same $x'$ by a common evaluation of the certificates.
These determine $c=D(a_0,x')$, then $a$ and $j$.
Let $T_0$ be the main lines with at least $3h/4$ eligible neighbors in $S$.
We have $T_0\subseteq T$ and $|T_0|\ge N^{1.98}$.
For $j\in T_0$ two such neighbors have distinct images on both $x_j$ and $L_j$, so $x_j\sim_{\rm pr}L_j$.
Each of these distinct lines contributes at least $3h/4$ distinct incidences.
Lemma~\ref{lem:incidence} gives
\[
 3h/4\le m_S/q+\sqrt{qm_S/|T_0|}=m_S/q+o(h),
\]
since $q\le N^{1.001}$ and $m_S\le N^2$.
Thus $m_S\ge hq/2$.
Take one representative per image of $S$.
At least $hm_S-N^{2.4}$ edges from them end in $T$, and local injectivity at each representative gives distinct incidences.
Applying Lemma~\ref{lem:incidence} again gives
$h-N^{2.4}/m_S\le m_T/q+\sqrt{qm_T/m_S}$.
Both errors are $o(h)$ since $q\ge N^{0.999}$ and $m_T\le N^2$.
Hence $m_T\ge hq/2$.
Some representative has at least $h/2$ neighbors in $T$, and every line of $T_0$ has at least that many in $S$.

Finally, in any drawing of $G$ over $R'$, dualize if needed to put $Z$ on the point side.
Lemma~\ref{lem:labels}(ii) gives all basic comparisons simultaneously in its normalized frame.
Thus evaluating the representatives preserves the field operations and $1$ by Lemma~\ref{lem:symbol}, giving an embedding $\varphi:R\to R'$.
The frame normalization followed by the displayed coordinate change takes $v_P$ to the intersection of the lines represented by $\varphi(L_j)$ for the two leaves at $P$.
This represents $\varphi(x_P)$, and the product matrix $U$ of the two changes is independent of $P$.
This proves (iii) and completes the proof of Proposition~\ref{prop:coord}.\hfill$\square$

\section{The Turán number and the number of graphs}\label{sec:orders}

Put $a_i=\nu_i/(1+\nu_i)$, so $a_1=a$, and set
\[
 \epsilon_0=\frac1{50000k^2},\qquad \zeta=10\epsilon_0,\qquad
 \theta=\frac a{a_2}-1=\frac{\nu-\nu_2}{\nu_2(1+\nu)}.
\]
Since $\nu-\nu_2=5\sqrt2\,\epsilon_0$, we have $3\epsilon_0<\theta<4\epsilon_0$ for large $k$.
We will find graphs $\Gamma$ of order $v_*\to\infty$ and $d=e(\Gamma)/v_*\asymp v_*^a$ such that, for $1\le t=n/v_*\le v_*^\zeta$,
\begin{equation}\label{eq:window}
 \ex(n,F)\le(1+o(1))nd,\qquad \ln Z_{n,F}(1/t)=O(nd).
\end{equation}
Both estimates will follow from the same drawings. For the first, we count edges. For the second, we count the choices of a neighbor in each fiber.

\subsection{The possible field orders}

Let $\ex_{J,F}(n)$ be the maximum number of edges in a bipartite graph of order $n$ with $J$ prescribed on one side and $F$ on the other, as in Section~\ref{sec:clean}.

\begin{lemma}\label{lem:mixed}
Let a bipartite graph on at most $n$ vertices satisfy the restrictions of Section~\ref{sec:clean}, with maximum degree at most $\Delta_0$ and at least $2nh+\sum_xw_x$ edges, where $h\ge n^{a-100\epsilon_0}$ and $w_x\ge0$.
Apply Propositions~\ref{prop:clean} and~\ref{prop:coord} in turn, starting the drawing on either side with its prescribed graph $F_i$.
Then the image sets satisfy Proposition~\ref{prop:model}\textnormal{(ii)} for $\mathcal M_i$, and
\begin{equation}\label{eq:range}
 (h/2)^{1/\nu_i}\le q\le 2n/h,\qquad |S|\ge hq/2.
\end{equation}
\end{lemma}

\begin{proof}
Here $h\ge N^{1-\eta}$ since $1-2a=117/(2k-117)$ and $\eta=k^{-1/2}$. Proposition~\ref{prop:clean} excludes $H_i$ with points on the chosen side, as required by Proposition~\ref{prop:coord}.
Each side has at least $hq/2$ images, so $q\le2n/h$.
Also $h/2>q^{\beta_0}+1$ since $a-(1-a)\beta_0=(\nu-\beta_0)/(1+\nu)>100\epsilon_0(1+\beta_0)$.
Some line has at least $h/2$ distinct point images on it.
Proposition~\ref{prop:model}(ii) now gives $hq/2\le q^{1+\nu_i}$ by counting line images.
\end{proof}

We first prove
\begin{equation}\label{eq:global}
 \ex(n,F)=O(n^{1+a}),\qquad
 \ex(n,J)=\Theta(n^{1+a_2}),\qquad \ex_{J,F}(n)=O(n^{1+a_2}).
\end{equation}
Write $\Psi$ for one of these functions and use $i=1,2,2$, respectively.
For a graph $G$ satisfying the degree bound, take a cut retaining at least half the edges, which exists by a random bipartition. For the last function use its given cut.
With $h=e(G)/(4n)$, the two bounds on $q$ give $h=O(n^{a_i})$. Below the threshold this is automatic since $a-a_2<4\epsilon_0$.

In any graph counted by $\Psi$, keep a maximal spanning subgraph of maximum degree at most $\lfloor\Delta_0\rfloor$.
By the bound just proved, the number $w$ of vertices attaining this degree is $O(n^{1+a_i-(1+\eta)/2})$.
Every omitted edge meets this set. If $w>0$, add a uniform $w$-subset of all vertices to the set. Each omitted edge survives with probability at least $w/n$, so at most $(n/w)\Psi(2w)$ were omitted, adding isolated vertices if necessary.
Thus $\Psi(n)\le Cn^{1+a_i}+(n/w)\Psi(2w)$, omitting the last term when $w=0$.
Since $w=o(n)$, induction gives $\Psi(n)\le C'n^{1+a_i}$ by taking $C'\ge2C$ to cover the initial orders and using $2^{1+a_i}(w/n)^{a_i}<1/2$ thereafter.
Substitution bounds the loss by $O(n^{1+a_i}(w/n)^{a_i})=o(n^{1+a-100\epsilon_0})$, since $a_i\eta/2>100\epsilon_0$.
The lower bound for $J$ follows from Proposition~\ref{prop:model}(i) and Lemma~\ref{lem:lifts}.

\subsection{Choosing the orders}\label{subsec:liftcount}

For each admissible $q$ put $L(q)=A(q)B(q)/(q(A(q)+B(q)))\asymp q^\nu$.
For each $s$ occurring in Section~\ref{sec:arith}, choose $q_*$ maximizing $L(q)$ over the nonempty finite set of orders corresponding to $s$.
Take $\Gamma$ with $A(q_*)$ points and $B(q_*)$ lines as in Proposition~\ref{prop:model}(i).
Then $v_*\asymp q_*^{1+\nu}$ and, by Lemma~\ref{lem:incidence},
\[
 d=e(\Gamma)/v_*=L(q_*)+O(\sqrt{q_*})\sim L(q_*)\asymp v_*^a.
\]
For $v_*\le n\le v_*^{1+\zeta}$, every admissible $q\le2n^{1-a+100\epsilon_0}$ has $L(q)\le L(q_*)$.
Indeed the upper bound is at most $q_*^{1+300\epsilon_0}$, so~\eqref{eq:gap} excludes later values of $s$. Earlier values give $q\le q_*^{(D_0+1)/(2D_0)}$, hence $L(q)=o(L(q_*))$.
In particular, every such $q$ is $O(q_*)$.

We claim that
\begin{equation}\label{eq:mixed}
 \ex_{J,F}(n)=O(nv_*^{a-\epsilon_0}).
\end{equation}
Set $h=v_*^{a-\epsilon_0}$. After imposing the degree bound, suppose there are still $2nh$ edges.
Start on the side prescribed $J$. By~\eqref{eq:range}, $q/q_*\to\infty$ since
$(1+\nu)(a-\epsilon_0)>\nu_2$.
The drawn graph on $S,T$ has at least
\[
 h|S|-n^{6/5}\ge h^2q/2-n^{6/5}\ge 2n^{1+a-100\epsilon_0}
\]
edges. The first loss counts edges to vertices outside $T$, each with fewer than $n^{1/5}$ neighbors in $S$. For the last inequality use $h^2q_*\asymp v_*^{1+a-2\epsilon_0}$ and $n\le v_*^{1+10\epsilon_0}$.
Apply Lemma~\ref{lem:mixed} to this graph starting on the other side with $h'=n^{a-100\epsilon_0}$. The new field has admissible order $q'$.
The first drawing restricts to the entire subgraph left by the second application of Proposition~\ref{prop:clean}, so Proposition~\ref{prop:coord}(iii) embeds the new field in the old one.
Both orders lie in $[n^{0.49},n^{0.51}]$. A proper subfield has order at most $\sqrt q$, so $q=q'=O(q_*)$, a contradiction.
The cost of the degree bound is $o(nh)$, proving~\eqref{eq:mixed}.

\subsection{Recording the edges}

We now work with an $F$-free graph on $n$ vertices in the range of~\eqref{eq:window}.
We record each direction of an edge separately, following~\cite[Section~2.2]{KWZ2}.
After imposing the degree bound write $G$ for the remaining graph. Set
\[
 \gamma=n^{-6\epsilon_0},\qquad h=n^{a-20\epsilon_0},
 \qquad \vol(U)=\sum_{x\in U}d_G(x).
\]
Start with $Z=V(G)$. While $\vol(Z)\ge\gamma n^{1+a}$ choose $U\subseteq Z$ maximizing $\gamma\vol(U)-2e(G[U])$.
Moving a single vertex gives $2d_G(x,U)\le\gamma d_G(x)$ inside $U$ and the reverse inequality in $Z\setminus U$.
Summing the latter gives $\gamma\vol(Z\setminus U)\le2\vol(U)$, so $\vol(U)\ge\gamma\vol(Z)/3$.
On the cut between $U$ and its complement use weights $(1-\gamma)d_G(x)$ on $U$ and zero elsewhere. The number of cut edges exceeds the weight sum by
\[
 \gamma\vol(U)-2e(G[U])\ge\gamma\vol(U)/2\ge\gamma^3 n^{1+a}/6\ge2nh .
\]
Apply Lemma~\ref{lem:mixed} starting in $U$, prescribing $F$ twice.
Record each drawn edge from $S$ to $T$ in that direction and remove $S$ from $Z$.
The degree guarantee and the definition of $T$ give at least $(1-\gamma)\vol(S)-n^{6/5}$ records.

Write $S_i,T_i,q_i$ for the sets and order at step $i$. The $S_i$ are disjoint.
By~\eqref{eq:range}, each has size at least a constant times $h^{1+1/\nu}=n^{1-20\epsilon_0/a}$, so there are at most $n^{41\epsilon_0}$ steps.
Adding the missing directions, the final volume and the cost of the degree bound, we find that at most
\[
 O\bigl(\gamma n^{1+a}+n^{6/5+41\epsilon_0}\bigr)=O(n^{1+a-6\epsilon_0})=o(nd/\log n)
\]
edges lack one or both records, by~\eqref{eq:global} and $d=\Omega(n^{a-5\epsilon_0})$.

We give one estimate for both counts. In a drawing of order $q$, write $u_P,w_j$ for the positive sizes of the fibers over points $P$ and lines $j$, interchanging the two classes if needed.
Write $n_1=\sum_Pu_P$ and $n_2=\sum_jw_j$ for the sizes of the two classes in this drawing.
Between two incident fibers the edges form a matching.
Thus the number of edges is at most $\min(u_P,w_j)$.
Give a matching of $m$ edges weight $t^{-m}$. Each vertex in the first fiber may have no neighbor or one of $w_j$ neighbors in the second fiber. Ignoring collisions gives the upper bound $(1+w_j/t)^{u_P}$ for the sum of weights.
Counting from either side, we obtain a common bound for the number of edges and the natural logarithm of the sum of weights, respectively,
\[
 \min\{u_P\rho(w_j),w_j\rho(u_P)\},
 \qquad \rho(s)=1\quad\text{or}\quad \rho(s)=\ln(1+s/t).
\]
We claim that in either case
\begin{equation}\label{eq:match}
 \sum_{P\in j}\min\{u_P\rho(w_j),w_j\rho(u_P)\}
 \le \frac{n_1}q\sum_j\rho(w_j)+\rho(n)\sqrt{qn_1n_2}.
\end{equation}

To see this, give a fiber of size $s$ the interval $[0,s/\rho(s)]$ and weight $\rho(s)$ on that interval, zero elsewhere. Write $b_s(y)$ for its weight at $y$.
The integral of $b_s$ is $s$, and that of $b_s^2$ is $s\rho(s)$. All integrals here are finite sums of rectangle areas.
The product of two weights is constant on the shorter interval, so
\[
 \int_0^\infty b_u(y)b_w(y)\,dy
 =\rho(u)\rho(w)\min\{u/\rho(u),w/\rho(w)\}
 =\min\{u\rho(w),w\rho(u)\}.
\]
Apply Lemma~\ref{lem:incidence} with weights $b_{u_P}(y),b_{w_j}(y)$ and integrate.
For the main term use $b_{w_j}(y)\le\rho(w_j)$ and integrate the point weights.
By Cauchy--Schwarz the integrated error is at most
$\sqrt{q\sum_Pu_P\rho(u_P)\sum_jw_j\rho(w_j)}\le\rho(n)\sqrt{qn_1n_2}$.
This proves~\eqref{eq:match}.

\subsection{The extremal and weighted bounds}\label{subsec:mixed}

If more than $2n^{1+a-100\epsilon_0}$ edges between $S_i,S_j$ have both records, then $q_i=q_j$ and one source set represents points and the other lines in their respective drawings.
To see this, apply Lemma~\ref{lem:mixed} to just these edges, starting in $S_i$ with $h'=n^{a-100\epsilon_0}$.
Both drawings restrict to the resulting subgraph, so the subfield argument proving~\eqref{eq:mixed} gives equality of all three orders, say $q$.
If the two source sets had the same role, the new source set would represent points in one old drawing and lines in the other.
By Proposition~\ref{prop:coord}(iii) these two image sets differ, after duality, by field isomorphisms and invertible matrices, which preserve collinearity.
The line images lie on at most $m^{k-1}$ dual lines, where $m=q^{1/k}$. By Proposition~\ref{prop:model}(ii), this gives
\[
 h'q/2\le m^{k-1}(C_0m^{k-117}+1)=O(q^{1+\nu-1/k}).
\]
But $q\le2n/h'$ and $a-(1-a)(\nu-1/k)=(1-a)/k>200\epsilon_0$, a contradiction.

Discarding the pairs of source sets at or below this threshold costs at most $2n^{1+a-18\epsilon_0}=o(nd)$ edges.
For each $q$ let $x_q,y_q$ be the total numbers of source vertices representing points and lines at order $q$.
Since $S_i\cap T_i=\varnothing$, the two records of an edge come from distinct steps. The remaining edges therefore have one record from each role at the same order.
At order $q$ the number of target images in a step is at most $B(q)$ for point sources and $A(q)$ for line sources.
Apply~\eqref{eq:match} with $\rho=1$ and sum separately over the steps of each role. Taking the smaller bound at each order gives
\[
 \sum_q\min\{x_q B(q)/q,y_q A(q)/q\}+n^{1.255+41\epsilon_0}
 \le \sum_q(x_q+y_q)L(q)+o(nd)\le (1+o(1))nd .
\]
Here the minimum is at most the average with weights $A(q),B(q)$, and $\sqrt{q_i}n\le n^{1.255}$.
For integer $t$ a lift gives $nd$ edges. For other $t$ add isolated vertices to a lift at $\lfloor t\rfloor v_*$. This gives $(1-o(1))nd$ edges whenever $t\to\infty$.

For the weighted count, specify the edges missing a direction in $o(nd)$ bits, using $O(\log n)$ bits per edge. The drawings also cost $o(nd)$ bits. Indeed, fix a field of each order in advance and list the classes, roles and normalized vectors in $O(n\log n)$ bits per step.
Assign each other edge to its record from the smaller vertex label.
For an upper bound we allow any matching between each pair of incident fibers, independently in all drawings. This counts every graph at least once, with its correct weight if we include the specified edges. Omitting the weight of those edges can only increase the bound.

Use~\eqref{eq:match} with $\rho(s)=\ln(1+s/t)$ at step $i$, taking the source as the point side so $n_1=|S_i|$ and $n_2\le n$.
Since $1/(1+y)\le y^{a-1}$ for $y>0$, integration gives $\ln(1+y)\le y^a/a$.
There are $O(q_i^{1+\nu})$ target images, so concavity gives
\[
 \sum_j\rho(w_j)\le\frac1{at^a}\sum_jw_j^a
 =O\bigl(q_i^{(1+\nu)(1-a)}(n/t)^a\bigr)=O(q_i d).
\]
Here $(1+\nu)(1-a)=1$ and $(n/t)^a=v_*^a\asymp d$.
The error per step is at most $n^{1.255}\ln(1+n)$.
Since $\sum_i|S_i|\le n$ and there are at most $n^{41\epsilon_0}$ steps, summing gives $\ln Z_{n,F}(1/t)=O(nd)$, including the cost of specifying the drawings and the missing edges.
This proves~\eqref{eq:window}.

\subsection{Proof of Theorem~\ref{thm:sparse}}\label{subsec:sparse}

Identify one point $f$ of $F$ with one point $j$ of $J$, keeping all other vertices distinct. The resulting graph $H$ is connected and bipartite and contains a cycle.
For $G\in\calF_n(H)$ let $X$ consist of the possible images of $f$ in embeddings of $F$ in $G$.
Write $z=|X|$ and $Y=[n]\setminus X$. Then $G[Y]$ is $F$-free.
At each $x\in X$ fix a copy of $F$ rooted at $x$, meaning $f$ maps to $x$. Write $B_x$ for its vertices other than $x$.
Every copy of $J$ rooted at $x$ (with $j$ mapped to $x$) meets $B_x$, or we have a copy of $H$.

Let $J^+$ consist of $v(F)$ copies of $J$ sharing only their vertex $j$.
Then $G[X]$ is $J^+$-free, since the $v(F)-1$ vertices of $B_x$ cannot meet all the disjoint parts of these copies at $x$.
In fact
\begin{equation}\label{eq:split-edges}
 \ex(z,J^+)=O(z^{1+a_2}),\qquad
 e_G(X,Y)=O(n+\ex_{J,F}(n))=o(nd/\log n).
\end{equation}
We prove both estimates by the same sampling argument.
In any $J^+$-free graph, for each vertex $x$ choose a maximal family of copies of $J$ rooted at $x$ and disjoint outside $x$.
Their vertices other than $x$ form a set of size at most $(v(F)-1)(v(J)-1)$ meeting every such rooted copy. Use these sets in the first estimate and the sets $B_x$ on $X$ in the second.

Sample vertices independently with probability $1/2$ and retain a sampled vertex if its set contains no sampled vertex, taking the sets on $Y$ empty.
The retained graph is $J$-free in the first case. In the second case its cut has no $J$ with points in $X$, and no $F$ with points in $Y$ by the definition of $Y$.
There are only linearly many pairs in which one end belongs to the set of the other.
Every other pair survives with probability bounded below by a positive constant, since we can sample its ends and exclude both sets.
Taking expectations and using~\eqref{eq:global} and~\eqref{eq:mixed} proves~\eqref{eq:split-edges}.

Now~\cite[Theorem~2]{FMS} applied to $J^+$ gives at most $\exp(Kz^{1+a_2})$ choices for $G[X]$ for a fixed $X$.
The partition and the crossing edges together have $\exp(o(nd))$ choices by~\eqref{eq:split-edges}, since each edge uses $O(\log n)$ bits.

We now use only these bounds and two facts. First, for some constant $c_*>0$ and $t\to\infty$ in our range,
\begin{equation}\label{eq:compare}
 \max\{\ex(n,F),c_* n^{1+a_2}\}\le \ex(n,H)\le (1+o(1))nd+O(n^{1+a_2}).
\end{equation}
Indeed $H$ contains both graphs, and the upper bound adds~\eqref{eq:split-edges} to $e(G[Y])\le\ex(n,F)$.
Second, connectedness gives
\begin{equation}\label{eq:product}
 f_{n-z}(H) f_z(F)\le f_n(H)
\end{equation}
by taking disjoint unions on fixed parts.

For part (i), take $\theta/2<x<y<\theta$ and $v_*^{1+x}\le n\le v_*^{1+y}$.
Then $n^{a_2}=o(d)$, so $\ex(n,H)\sim nd$ by~\eqref{eq:compare} and the lifts.
Lemma~\ref{lem:count} gives $\ln f_n(H)\ge nd(\ln t-2)$, with $\ln t\ge x\ln n/(1+y)$.
Take $n_0=\lceil v_*^{1+x}\rceil$ and $0<\delta_0<(y-x)/(1+x)$.

For part (ii), let $g$ be as in the theorem, with $C$ to be fixed below.
Choose $n_i$ for the $i$th model to be the first integer $n\ge n_-=\lceil v_*^{1+\theta/2}\rceil$ with $g(n)\ex(n,H)\ge nd$.
Such an integer exists by $n_+=\lfloor v_*^{1+\zeta}\rfloor$, since $n_+^{a_2}/(d\log n_+)\to\infty$.
For $n_i/2\le n\le n_i$ we have
\begin{equation}\label{eq:crossing}
 \frac{n-1}{n_i-1}\le \frac{g(n)\ex(n,H)}{nd}\le 1+o(1).
\end{equation}
The lower bound follows by taking a random $n$-subset of an extremal graph on $n_i$ vertices and using $g(n)\ge g(n_i)$.
For $n\le n_-$ in this interval use~\eqref{eq:compare} and $n_-^{a_2}=o(d)$. For $n_-<n<n_i$ use minimality.
If $n_i>n_-$, the lower bound at $n_i-1$ follows in fact with the ratio at $n_i$ multiplying its left side, so that ratio is at most $(n_i-1)/(n_i-2)$.

Throughout this half interval $\ln t\ge c_0\log n$ for some $c_0>0$ independent of $g$.
Equations~\eqref{eq:compare} and~\eqref{eq:crossing} give $n^{a_2}\le 2d\log n/(c_* C)$.
Fix $C$ large enough that $K n^{a_2}\le d\ln t/2$.
For a uniform $G\in\calF_n(H)$, the count above and~\eqref{eq:product} give
\[
 \mathbb P(|X|=z)
 \le \frac{\exp(Kz^{1+a_2}+o(nd)) f_{n-z}(H)}{f_n(H)}
 \le \exp\bigl(3nd-\tfrac12 zd\ln t\bigr),
\]
where the last step uses Lemma~\ref{lem:count} for $f_z(F)$.
The sum over $z\ge 8n/\ln t$ is at most $(n+1)\exp(-nd)$.
For smaller $z$, we have $z^{1+a_2}=O(nd/(\ln t)^{a_2})=o(nd)$.
Thus~\eqref{eq:split-edges} and~\eqref{eq:window} give $e(G)\le(1+o(1))nd$ and only $\exp(o(nd))$ choices outside $G[Y]$.

For the lower bound, extend $G[Y]$ by isolated vertices on $X$. For fixed $X$ this is an injection into $\calF_n(F)$.
Since $f_n(H)\ge f_n(F)$, Lemma~\ref{lem:count} and~\eqref{eq:window} bound the proportion with small $z$ and $e(G)\le(1-\eps)nd$ by $\exp(-\Omega_\eps(nd\ln t))$ for every fixed $\eps>0$.
Thus $e(G)=(1+o(1))nd$ with probability tending to one uniformly. On $(1-\eps/8)n_i\le n\le n_i$, the left side of~\eqref{eq:crossing} is at least $1-\eps/6$ for large $i$, proving the claimed edge bounds.
Finally, at least half the graphs have at most $2nd$ edges. Counting these by $(\lfloor2nd\rfloor+1)n^{4nd}$ and using Lemma~\ref{lem:count} for the reverse bound gives
$\log f_n(H)=\Theta(nd\log n)$, as required by~\eqref{eq:crossing}.\hfill$\square$

\subsection{Proof of Corollary~\ref{cor:balanced}}\label{subsec:balanced}

Let $B=F$ or $H$. Take $t=\lfloor v_*^{\theta/2}\rfloor$ and $n=tv_*$, so $\ex(n,B)\sim nd$ by~\eqref{eq:window}, the lifts and~\eqref{eq:compare}.
In place of the matching on each pair of adjacent fibers take all $t^2$ edges.
Keep any $\kappa\ex(n,B)$ edges, where $\kappa=\lfloor t^2e(\Gamma)/\ex(n,B)\rfloor\sim t$, and call this graph $G$.
Every copy of $B$ contains a copy of $F$. By Lemma~\ref{lem:lifts} its projection fails local injectivity.
It therefore contains adjacent edges whose other ends lie in the same fiber.
There are at most $(t-1)e(G)$ such unordered pairs in $G$, since each edge has at most $t-1$ partners at each end and we count each pair twice.
For a nonempty family $\calH$ of copies, summing~\eqref{eq:balanced} over these pairs would give
\[
 |\calH|\le\sum_S d_{\calH}(S)
 \le (t-1)e(G)\frac{C|\calH|}{\kappa^{1+\eps}e(G)}=o(|\calH|),
\]
a contradiction. Each copy contributes once for each such pair it contains.\hfill$\square$

\section{Preliminaries for the positive results}\label{sec:prepos}

In Sections~\ref{sec:prepos}--\ref{sec:growth}, $H$ is any fixed bipartite graph containing a cycle.
For the order $n$ under consideration, write $M_H=\ex(n,H)$.

A hypergraph $\mathcal J$ consists of a finite vertex set and a family of subsets called edges.
It has rank at most $r$ if each edge has size at most $r$, and is $r$-uniform if each has size $r$.
An independent set contains no edge.
Write $\alpha(\mathcal J)$ for the maximum size of an independent set, $e(\mathcal J)$ for the number of edges and $\Delta_i(\mathcal J)$ for the maximum number of edges containing a common set of $i$ vertices.

\begin{lemma}[Balogh, Morris, and Samotij~{\cite[Proposition~3.1]{BMS}}]\label{lem:BMS}
For every integer $r\ge2$ and $L>0$, there exists $\delta\in(0,1)$ with the following property.
Let $\mathcal J$ be an $r$-uniform hypergraph on $N$ vertices with at least one edge and
$\Delta_i(\mathcal J)\le Lp^{i-1}e(\mathcal J)/N$ for $1\le i\le r$, where $0<p<1$.
There is a map $T\mapsto C(T)\subseteq V(\mathcal J)$ such that each independent set $I$ contains a set $T$ with
\[
 |T|\le(r-1)pN,\qquad I\setminus T\subseteq C(T),\qquad |C(T)|\le(1-\delta)N.
\]
\end{lemma}

Define the $2$-density $m_2(H)$ and the exponent $b_H$ by
\[
 m_2(H)=\max_{\substack{J\subseteq H\\v(J)\ge3}}\frac{e(J)-1}{v(J)-2},
 \qquad b_H=2-\frac1{m_2(H)}.
\]
A cycle gives $m_2(H)>1$, so $1<b_H<2$.
Choose a maximizer $J_*$ with the fewest edges.
It has at least three edges and no isolated vertex, since deleting an isolated vertex would increase the ratio.
Every proper subgraph with at least two edges therefore has a smaller ratio.
Thus $J_*$ is strictly $2$-balanced, and we may use the following bounds.

\begin{lemma}[Ferber, McKinley, and Samotij~\cite{FMS}]\label{lem:FMS}
With $\xi_H=1/(e(J_*)-1)$, we have
\[
 \ex(n,J_*)=\Omega(n^{b_H}(\log n)^{\xi_H}),\qquad
 \log f_n(J_*)=\Omega(n^{b_H}(\log n)^{1+\xi_H}).
\]
Both bounds hold with $H$ in place of $J_*$ since every $J_*$-free graph is $H$-free.
\end{lemma}

We also use the following estimates~\cite{ARS,Survey,KST,MS}.

\begin{lemma}\label{lem:classic}
For fixed integers $2\le s\le t$, $\ex(n,K_{s,t})=O(n^{2-1/s})$, with a matching lower bound if $t>(s-1)!$.
Also, $\ex(n,C_{2\ell})=\Theta(n^{1+1/\ell})$ for $\ell\in\{2,3,5\}$, and $\ex(n,T)=O(n)$ for every fixed tree $T$ with at least one edge.
\end{lemma}

\section{Proof of Theorem~\ref{thm:upper}}\label{sec:shadow}

The lower shadow $\partial\calA$ of a family $\calA$ consists of the sets obtained by deleting one element from a member of $\calA$.

\begin{lemma}\label{lem:shadow}
If $\calA$ is a nonempty family of independent $j$-sets in a hypergraph $\mathcal J$ of rank at most $r$, where $j\ge1$ and $r\ge2$ are integers, then
\[
 |\partial\calA|\ge\frac{j|\calA|^{1-1/j}}{(r-1)(\alpha(\mathcal J)-j+1)}.
\]
\end{lemma}

\begin{proof}
Order the vertices as $1,\ldots,N$.
Among the members of $\calA$ that agree with $X\subseteq[N]$ on $[i-1]$, let $p_i(X)$ be the fraction containing $i$.
Set $p_i(X)=0$ if no member agrees with $X$ on $[i-1]$.
For $I\in\calA$, the chain rule applied to a uniformly chosen member of $\calA$ gives
\begin{equation}\label{eq:tel}
 \prod_{i\in I}p_i(I)\prod_{i\notin I}(1-p_i(I))=1/|\calA|.
\end{equation}

Put $q_i(X)=p_i(X)/(r-1)$ and take independent uniform random variables $\omega_1,\ldots,\omega_N$ on $[0,1]$.
Starting from an independent set $X$, visit the vertices outside $X$ in order.
If adding $i$ would create an edge, skip $i$ without inspecting $\omega_i$.
Otherwise inspect $\omega_i$ and add $i$ if $\omega_i\le q_i(X)$.
If $w_X(v)$ is the probability that the final set contains $v$, then
\begin{equation}\label{eq:cap}
 \sum_{v\notin X} w_X(v)\le\alpha(\mathcal J)-|X|,
\end{equation}
since the sum counts the expected number of additions.

Fix $I\in\calA$ and run the procedure from $I$.
Whenever adding $i$ would create an edge, let $E_i$ be the first such edge in a fixed ordering.
For $v\in I$, let $B_v$ consist of the indices $i<v$ for which $E_i$ was chosen and contains $v$.
Since $i\in E_i\setminus I$, each $i$ belongs to at most $r-1$ sets $B_v$.

\begin{claim}\label{cl:transfer}
For every $v\in I$,
\begin{equation}\label{eq:couple}
 w_{I\setminus\{v\}}(v)\ge
 \mathbb E\left[q_v(I)\prod_{i\in B_v}(1-q_i(I))\right].
\end{equation}
\end{claim}

\begin{proof}[Proof of Claim~\ref{cl:transfer}]
Run the procedure from $I\setminus\{v\}$ with the same random variables.
The thresholds agree through step $v$, since the initial sets agree on $[v-1]$.
Condition on the sequence of decisions in the first run.
The variables $\omega_v$ and $\omega_i$ for $i\in B_v$ remain independent and uniform, since the specified sequence imposes conditions only on the variables inspected.

Suppose $\omega_i>q_i(I)$ for all $i\in B_v$.
Until step $v$, the second set then equals the first with $v$ removed.
Indeed, each allowed addition in the first run is still allowed, with the same test.
For a forbidden addition, either $E_i$ still rules it out or $i\in B_v$ and $\omega_i>q_i(I)$.
At step $v$ we can add $v$ to recover the first set.
The conditional probability of these inequalities together with $\omega_v\le q_v(I)$ is the product inside the expectation in~\eqref{eq:couple}. Averaging proves the claim.
\end{proof}

By Bernoulli's inequality, $(1-q_i(I))^{r-1}\ge1-p_i(I)$.
The multiplicity bound on the $B_v$ and~\eqref{eq:tel} therefore give
\[
 \prod_{v\in I}\left(q_v(I)\prod_{i\in B_v}(1-q_i(I))\right)
 \ge\frac{1}{(r-1)^j|\calA|}.
\]
By the arithmetic--geometric mean inequality and Claim~\ref{cl:transfer},
$\sum_{v\in I}w_{I\setminus\{v\}}(v)\ge j/((r-1)|\calA|^{1/j})$.
Sum over $I\in\calA$ and group by $X=I\setminus\{v\}$.
Each pair $(X,v)$ occurs at most once, so~\eqref{eq:cap} bounds the sum by $(\alpha(\mathcal J)-j+1)|\partial\calA|$.
\end{proof}

For the rest of this section and Section~\ref{sec:growth}, put $r=e(H)$.

\begin{proposition}\label{prop:tail}
Suppose $n\ge2$ and $f_n(H)\le B^{M_H}$ with $B\ge2$.
For each positive integer $h$ with $16(r-1)Bh\le M_H$,
\[
 \sum_{m>M_H-h} f_{n,m}(H)\le 2^{-h} f_n(H).
\]
\end{proposition}

\begin{proof}
On the edges of the complete graph $K_n$, take the hypergraph whose edges are the distinct edge sets of copies of $H$.
Its independent sets correspond to the graphs in $\calF_n(H)$, so its independence number is $M_H$.
For $1\le m\le M_H$, the family of independent $m$-sets is nonempty and its shadow has size at most $f_{n,m-1}(H)$.
Thus Lemma~\ref{lem:shadow} and $f_{n,m}(H)\le B^{M_H}$ give
\begin{equation}\label{eq:ratio}
 \frac{f_{n,m}(H)}{f_{n,m-1}(H)}
 \le(r-1)\frac{M_H-m+1}{m} B^{M_H/m}.
\end{equation}
If $M_H-2h<m\le M_H$, then $m\ge M_H/2$ and
$(M_H/m-1)\ln B\le4hB/M_H\le1/4$.
Thus $B^{M_H/m}<2B$ and~\eqref{eq:ratio} is at most $8(r-1)Bh/M_H\le1/2$.
For $M_H-h<m\le M_H$, multiplying the bounds at $m-h+1,\ldots,m$ gives $f_{n,m}(H)\le 2^{-h}f_{n,m-h}(H)$.
Summing over these $m$ proves the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
Choose a fixed $B\ge2$ as in Proposition~\ref{prop:tail} for all large $n$.
Put $\eps=\eta=1/(32(r-1)B)$ and $h=\floor{2\eps M_H}$.
As trees are $H$-free, $M_H\ge n-1$, and we have $h>\eps M_H$ for large $n$.
The proposition then gives $|\calF_n^\eps(H)|\le 2^{-h}f_n(H)$.
\end{proof}

\section{Growth of the Turán number and the proof of Theorem~\ref{thm:main}}\label{sec:growth}

For $n\ge2$ and $b_H<\tau<2$, suppose
\begin{equation}\label{eq:power}
 \ex(j,H)\le A(j/n)^\tau\qquad(2\le j\le n).
\end{equation}
In particular, $A\ge M_H$.
Put
\[
 \lambda_\tau=\frac{2-b_H}{2-\tau}>1,\qquad
 \sigma_\tau=1-\frac1{\lambda_\tau}=\frac{\tau-b_H}{2-b_H}.
\]
In the notation of Section~\ref{sec:outline}, write $Z_n(x)=Z_{n,H}(x)$ for $0<x\le1$.

\subsection{Counting graphs with a weight on each edge}

We first adapt the argument of~\cite{FMS,JL,MS} to the range of orders in~\eqref{eq:power}.

\begin{lemma}\label{lem:split}
Suppose~\eqref{eq:power} holds and $U$ is a graph on $[n]$ with $\kappa=e(U)/A\ge8$.
Put $p=(4/\kappa)^{\lambda_\tau}$.
There is a nonempty $r$-uniform hypergraph $\mathcal J$ on $E(U)$ whose edges are distinct edge sets of copies of $H$ in $U$, with
\[
 \Delta_i(\mathcal J)\le 2^{r+2}p^{i-1}e(\mathcal J)/e(U)
 \qquad(1\le i\le r).
\]
Consequently, for some $\delta\in(0,1)$ depending only on $r$, there is a map $T\mapsto C(T)\subseteq E(U)$ such that each $H$-free spanning subgraph $I$ of $U$ admits $T\subseteq E(I)$ with
\[
 |T|\le(r-1)pe(U),\qquad E(I)\setminus T\subseteq C(T),\qquad
 |C(T)|\le(1-\delta)e(U).
\]
\end{lemma}

\begin{proof}
Among hypergraphs on $E(U)$ whose edges are distinct edge sets of copies of $H$, choose $\mathcal J$ maximal subject to $\Delta_i(\mathcal J)\le\lceil p^{i-r}\rceil$ for $1\le i\le r$.
Let $\mathcal S_i$ consist of the $i$-sets contained in exactly $\lceil p^{i-r}\rceil$ edges of $\mathcal J$.
Every copy of $H$ in $U$ contains such a set.
Indeed, the edges of $\mathcal J$ belong to $\mathcal S_r$, and any other copy containing no member of $\bigcup_i\mathcal S_i$ could be added.

\begin{claim}\label{cl:saturated}
We have $e(\mathcal J)\ge 2^{-r-1}e(U)p^{1-r}$.
\end{claim}

\begin{proof}[Proof of Claim~\ref{cl:saturated}]
Retain each vertex independently with probability $z=(4/\kappa)^{1/(2-\tau)}$, so $p=z^{1/m_2(H)}$.
Let $Y$ be the number of retained vertices and $W$ the number of sets in $\bigcup_i\mathcal S_i$ present in the induced graph.
Deleting one edge from each such set leaves an $H$-free graph and costs at most $W$ edges.
For $Y\ge2$, we have $Y^2\le2Y(Y-1)$, so~\eqref{eq:power} gives $\ex(Y,H)\le A(2Y(Y-1)/n^2)^{\tau/2}$, and for $Y<2$ no edges remain.
The induced graph has $e(U)z^2$ edges in expectation. Since $\mathbb E[Y(Y-1)]=n(n-1)z^2$, Jensen's inequality for the concave function $s\mapsto s^{\tau/2}$ gives
\[
 e(U)z^2-\mathbb E W\le A(2z^2)^{\tau/2}\le 2Az^\tau=e(U)z^2/2.
\]
Each member of $\mathcal S_i$ spans at least $2+(i-1)/m_2(H)$ vertices, by the definition of $m_2(H)$ for $i\ge2$ and directly for $i=1$.
Its probability of being present is at most $z^2p^{i-1}$.
Counting incidences with edges of $\mathcal J$ gives
$|\mathcal S_i|p^{i-r}\le\binom ri e(\mathcal J)$, so
\[
 \tfrac12 e(U)z^2\le\mathbb E W
 \le z^2\sum_{i=1}^r |\mathcal S_i|p^{i-1}
 \le 2^rz^2p^{r-1}e(\mathcal J).\qedhere
\]
\end{proof}

Since $\lceil p^{i-r}\rceil\le2p^{i-r}$, Claim~\ref{cl:saturated} gives the stated degree bounds.
Now apply Lemma~\ref{lem:BMS} with $L=2^{r+2}$, as $E(I)$ is independent in $\mathcal J$.
\end{proof}

\begin{lemma}\label{lem:weight}
Under~\eqref{eq:power}, $Z_n(x)\le\exp(CAx^{\sigma_\tau})$ for $0<x\le1$, where $C=C(H,\tau)\ge1$.
\end{lemma}

\begin{proof}
Write $Z(U,x)$ for the sum defining $Z_n(x)$ restricted to spanning subgraphs of $U$.
Start with $U=K_n$ and put $h_0=8x^{-1/\lambda_\tau}$.
If $e(U)\le h_0A$, stop and use $\ln Z(U,x)\le e(U)\ln(1+x)\le 8Ax^{\sigma_\tau}$.

Otherwise put $t=e(U)/(h_0A)>1$ and $y=t^{\lambda_\tau}$.
In Lemma~\ref{lem:split} we then have $p=(4/(th_0))^{\lambda_\tau}\le x/y$.
For each $I$ choose one $T$ as in that lemma.
For fixed $T$, the edges of $T$ contribute $x^{|T|}$ and the remaining edges lie in $C(T)\setminus T$.
Thus, for a spanning $U'\subseteq U$ maximizing $Z(U',x)$ subject to $e(U')\le(1-\delta)e(U)$,
\[
 \frac{Z(U,x)}{Z(U',x)}
 \le\sum_{0\le i\le(r-1)pe(U)}\binom{e(U)}i x^i
 \le y^{(r-1)pe(U)}(1+x/y)^{e(U)},
\]
where the last step uses $x^i=y^i(x/y)^i$.
Using $\ln(1+x/y)\le x/y$, we bound the natural logarithm of the ratio by
\[
 \frac{xe(U)}y\bigl(1+(r-1)\ln y\bigr)
 =8Ax^{\sigma_\tau}t^{1-\lambda_\tau}
   \bigl(1+(r-1)\lambda_\tau\ln t\bigr).
\]
Since $\ln t=O(t^{(\lambda_\tau-1)/2})$, this is $O(Ax^{\sigma_\tau}t^{-(\lambda_\tau-1)/2})$.
Repeat with $U'$.
Each new $t$ is at most $(1-\delta)$ times the preceding one, so in reverse order the factors $t^{-(\lambda_\tau-1)/2}$ are bounded by a geometric series starting at one.
Adding the final bound proves the lemma.
\end{proof}

\subsection{The growth of the Turán number}

\begin{theorem}\label{thm:quant}
Under~\eqref{eq:power} there are constants $c,C>0$ depending only on $H$ and $\tau$ such that
\[
 f_n(H)^{1/M_H}\le C(A/M_H)^{1/\sigma_\tau}.
\]
For all sufficiently large such $n$ and every $B\ge f_n(H)^{1/M_H}$, all but at most $\exp(-cM_H/B)f_n(H)$ graphs $G\in\calF_n(H)$ satisfy
\begin{equation}\label{eq:quantineq}
 \frac{c\log f_n(H)}{1+\log(A/M_H)}
 \le e(G)\le(1-c/B)M_H.
\end{equation}
\end{theorem}

\begin{proof}
Let $C_1\ge1$ be the constant in Lemma~\ref{lem:weight}.
Choose $x$ by $C_1Ax^{\sigma_\tau}=M_H(\ln 2)/2$. Since $A\ge M_H$, we have $0<x<1$.
Then
\[
 x^{M_H}f_n(H)\le Z_n(x)\le2^{M_H/2}\le f_n(H)^{1/2}.
\]
The first two inequalities give $f_n(H)^{1/M_H}\le\sqrt2/x$ as required.
For $m=\log f_n(H)/(4\log(1/x))$, the number of graphs with at most $m$ edges is bounded by $x^{-m}Z_n(x)\le f_n(H)^{3/4}$ as in Section~\ref{sec:outline}.
This proves the lower bound outside that family, as $\log(1/x)=O(1+\log(A/M_H))$.

For the upper bound set $B_*=f_n(H)^{1/M_H}\ge2$.
Summing over all graphs with edge weight $y=M_H/n^2$ gives $y^{M_H}f_n(H)\le(1+y)^{\binom n2}\le\ee^{M_H/2}$, so
$M_H/B_*\ge M_H^2/(\sqrt{\ee}\,n^2)\to\infty$ by Lemma~\ref{lem:FMS}.
Hence $h=\floor{M_H/(16(r-1)B_*)}=\Omega(M_H/B_*)$.
By Proposition~\ref{prop:tail} all but a proportion $2^{-h}$ have at most $M_H-h$ edges.
Since $B_*\le B$, choosing $c$ small enough gives both $h\ge cM_H/B$ and
$f_n(H)^{-1/4}+2^{-h}\le\exp(-cM_H/B)$.
\end{proof}

If $A=O(M_H)$, Theorem~\ref{thm:quant} gives $B=O(1)$ and hence~\eqref{eq:interval} with exceptional proportion $\exp(-\Omega(M_H))$, since $\log f_n(H)\ge M_H$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose $M_H=\Theta(n^\alpha)$.
Lemma~\ref{lem:FMS} gives $\alpha>b_H$, while $H\subseteq K_{s,t}$ for some $2\le s\le t$ gives $\alpha\le 2-1/s<2$ by Lemma~\ref{lem:classic}.
Choose $C_2\ge16$ large enough that $\ex(j,H)\le C_2j^\alpha$ for all $j\ge1$. Then~\eqref{eq:power} holds with $\tau=\alpha$ and $A=C_2n^\alpha=O(M_H)$, so the preceding paragraph applies.
\end{proof}

\subsection{Balanced supersaturation under a growth condition}\label{subsec:growth-apps}

When $M_H=\Theta(n^\alpha)$, Jiang and Longbrake~\cite[Theorem~2.1]{JL} give~\eqref{eq:balanced} with $\eps=\lambda_\alpha-1$.
Indeed, the preceding proof gives their hypotheses with uniformity $2$ and $C_2\ge16$.
For $e(G)=kM_H$, their parameter $e(G)/n^\alpha$ is $\Theta(k)$. Replacing it by $k$ costs a constant factor, since the exponent $\lambda_\alpha(|S|-1)$ is at most $\lambda_\alpha(r-1)$.

We can also deduce~\eqref{eq:balanced} at a single order $n$ from Lemma~\ref{lem:split}. Suppose that for fixed $D\ge1$ and $b_H<\tau<2$,
\begin{equation}\label{eq:localgrowth}
 \ex(j,H)\le D(j/n)^\tau M_H\qquad(2\le j\le n).
\end{equation}
Set $A=DM_H$ in~\eqref{eq:power}.
For all large such $n$, Theorem~\ref{thm:quant} gives the conclusion of Theorem~\ref{thm:main}.
If $e(G)=kM_H$ and $k\ge8D$, apply Lemma~\ref{lem:split} with $U=G$ and $\kappa=k/D$.
Choose one copy for each edge of $\mathcal J$, even if isolated vertices allow several copies with that edge set.
The resulting family $\calH$ satisfies, for every $S\subseteq E(G)$ with $1\le i=|S|\le e(H)$,
\[
 d_{\calH}(S)\le\Delta_i(\mathcal J)
 \le 2^{e(H)+2}(4D/k)^{\lambda_\tau(i-1)}|\calH|/e(G).
\]
This gives~\eqref{eq:balanced} with $\eps=\lambda_\tau-1$.

\begin{corollary}\label{cor:scale}
If for some integer $L\ge2$,
\begin{equation}\label{eq:growth}
 \liminf_{j\to\infty}\frac{\ex(Lj,H)}{\ex(j,H)}>L^{b_H},
\end{equation}
then the conclusion of Theorem~\ref{thm:main} and Conjecture~\ref{conj:balanced} hold for $H$.
\end{corollary}

\begin{proof}
Choose $b_H<\tau<2$ and $j_0\ge v(H)$ such that $\ex(Lj,H)\ge L^\tau\ex(j,H)$ for $j\ge j_0$.
For $j\ge v(H)$ the function $\ex(j,H)$ is nondecreasing, since adding isolated vertices cannot create a copy of $H$.
Indeed, any new vertices used by a copy could be replaced by unused old vertices.
For $j_0\le j\le n$ choose $i$ with $L^ij\le n<L^{i+1}j$.
Then
\[
 M_H\ge\ex(L^ij,H)\ge L^{\tau i}\ex(j,H)\ge L^{-\tau}(n/j)^\tau\ex(j,H).
\]
Taking $j=j_0$ gives $n^\tau=O(M_H)$, so enlarging $D=L^\tau$ covers $2\le j<j_0$ in~\eqref{eq:localgrowth}.
The result follows, increasing $k_0$ to exclude the finitely many smaller orders since $k\le\binom n2$.
\end{proof}

For $M_H=\Theta(n^\alpha(\log n)^w)$ with $\alpha>b_H$ and $w\in\mathbb R$, the lower limit in~\eqref{eq:growth} is at least $c_3L^\alpha$ with $c_3>0$ independent of $L$, since $\log(Lj)/\log j\to1$ for each fixed $L$.
Thus sufficiently large $L$ works.

Even an upper bound $M_H=O(n^\tau)$ with $b_H<\tau<2$ gives, for some $c>0$ and almost all $G\in\calF_n(H)$,
\begin{align*}
 e(G)&\ge c\max\left\{n^{b_H}(\log n)^{\xi_H},\frac{M_H}{\log(2+n^\tau/M_H)}\right\},\\
 M_H-e(G)&\ge c\,\frac{M_H^2}{n^2}
 \left(\frac{M_H}{n^{b_H}}\right)^{(2-\tau)/(\tau-b_H)}.
\end{align*}
Such a $\tau$ exists by Lemma~\ref{lem:classic}.
Take $A=C_2n^\tau$ in~\eqref{eq:power} with $C_2$ sufficiently large.
In~\eqref{eq:quantineq} the denominator $1+\log(A/M_H)$ is $O(\log(2+n^\tau/M_H))$, hence also $O(\log n)$.
The latter estimate with Lemma~\ref{lem:FMS} gives the first term in the maximum, and the former with $\log f_n(H)\ge M_H$ gives the second.
To bound $M_H-e(G)$, take $B=C(A/M_H)^{1/\sigma_\tau}$ as in Theorem~\ref{thm:quant}.
Then
\[
 M_H/B\asymp M_H(M_H/n^\tau)^{1/\sigma_\tau}
 =\frac{M_H^2}{n^2}\left(\frac{M_H}{n^{b_H}}\right)^{(2-\tau)/(\tau-b_H)}
 \longrightarrow\infty
\]
by Lemma~\ref{lem:FMS}, so the exceptional proportion tends to zero.
In particular, $M_H=O(n^{b_H}(\log n)^{\xi_H})$ implies the lower bound in Conjecture~\ref{conj:BBS}.

\subsection{Graphs with a prescribed Turán exponent}\label{subsec:exponents}

If $\ex(n,H)=\Theta(n^\alpha)$, then $\alpha$ is the Turán exponent of $H$ and Conjectures~\ref{conj:count}, \ref{conj:BBS}, and~\ref{conj:balanced} hold for $H$.
Examples include $C_4,C_6,C_{10}$ and $K_{s,t}$ with $2\le s\le t$ and $t>(s-1)!$ by Lemma~\ref{lem:classic}.
A theta graph consisting of $t$ internally vertex-disjoint paths of length $\ell$ with common endpoints has exponent $1+1/\ell$ for fixed $\ell\ge2$ and sufficiently large fixed $t$~\cite{Conlon,FS}, and for $\ell=4$ and every $t\ge3$~\cite{FS,VW}.
Subdividing each edge of $K_{s,t}$ once gives exponent $3/2-1/(2s)$ for fixed $s\ge2$ and sufficiently large fixed $t$~\cite{CJL}.

Theorem~\ref{thm:main} also applies to both examples of Kang, Wang, and Zhao answering questions of Erdős~\cite{Erdos}.
In~\cite{KWZ1}, $\ex(n,H)/n^{3/2}$ stays between positive constants but does not converge.
In~\cite{KWZ2}, $\ex(n,H)\sim cn^\alpha$ with $c>0$ and irrational $\alpha$.

Bukh and Conlon~\cite{BC} realized every rational exponent in $(1,2)$ by forbidding a finite family of graphs.
Conlon et al.~\cite{ConlonEtAl} presented a proof attributed to Epoch AI that a single graph suffices.
In their notation, a rooted graph $(Q,R)$ has a nonempty proper set $R$ of roots in $V(Q)$.
Its power $Q^\ell$ is the union of $\ell$ copies sharing precisely the corresponding roots, with each edge counted once.

\begin{lemma}[Conlon et al.~{\cite[Section~2]{ConlonEtAl}}]\label{lem:realization}
For each rational $\alpha\in(1,2)$, some connected rooted bipartite graph $(Q,R)$ satisfies $\ex(n,Q^\ell)=\Theta(n^\alpha)$ for every sufficiently large fixed integer $\ell$.
\end{lemma}

\begin{corollary}\label{cor:rational}
For each rational $\alpha\in(1,2)$, infinitely many pairwise nonisomorphic connected bipartite graphs $H$ containing a cycle have Turán exponent $\alpha$ and satisfy the conclusion of Theorem~\ref{thm:main}.
\end{corollary}

\begin{proof}
The powers in Lemma~\ref{lem:realization} are connected through the roots, inherit the bipartition of $Q$ and have distinct orders $|R|+\ell(v(Q)-|R|)$.
For large $\ell$ they contain a cycle, since Lemma~\ref{lem:classic} gives $\ex(n,T)=O(n)$ for every tree $T$ with an edge.
Now apply Theorem~\ref{thm:main}.
\end{proof}

\subsection{Even cycles and the logarithmic density of orders}\label{subsec:density}

For $\Rr\subseteq\mathbb N$, let $\underline{\delta}_{\log}(\Rr)$ and $\overline{\delta}_{\log}(\Rr)$ be its lower and upper logarithmic densities, the lower and upper limits of $(\ln x)^{-1}\sum_{n\in\Rr,\,n\le x}1/n$ as $x\to\infty$.
Write $\beta_-(H)$ and $\beta_+(H)$ for the lower and upper limits of $\ln\ex(n,H)/\ln n$ as $n\to\infty$.

\begin{corollary}\label{cor:density}
Suppose $b_H<\tau<\beta_+(H)$.
Then the conclusion of Theorem~\ref{thm:main} holds on a set $\Rr$ of orders satisfying
\[
 \underline{\delta}_{\log}(\Rr)\ge\frac{\beta_-(H)-\tau}{2-\tau},
 \qquad
 \overline{\delta}_{\log}(\Rr)\ge\frac{\beta_+(H)-\tau}{2-\tau}.
\]
For each fixed $L\ge2$, we may choose $\Rr$ to contain every integer in $[N/L,LN]$ for infinitely many $N$.
\end{corollary}

\begin{proof}
Put $u_n=\ln(\ex(n,H)/n^\tau)$ and $U_n=\max_{2\le j\le n}u_j$.
For $n>v(H)$, monotonicity and deletion of a minimum-degree vertex give
\[
 (1-2/n)\ex(n,H)\le\ex(n-1,H)\le\ex(n,H).
\]
Taking natural logarithms yields
\[
 -\tau\ln\frac n{n-1}\le u_n-u_{n-1}
 \le\ln\frac n{n-2}-\tau\ln\frac n{n-1}
 =\frac{2-\tau}{n}+O(n^{-2}).
\]
The maximum increases only at indices in $\Rr_0=\{n\ge2:u_n=U_n\}$, and then by at most $u_n-u_{n-1}$.
Thus $u_x\le U_x\le O(1)+(2-\tau)\sum_{n\in\Rr_0,\,n\le x}1/n$ for integers $x\ge2$.
Divide by $\ln x$ and take lower and upper limits to obtain the two density bounds for $\Rr_0$.

Since $\beta_+(H)>\tau$, $u_n$ is unbounded above and $\Rr_0$ is infinite.
Both $u_n$ and $U_n$ have increments of absolute value $O(1/n)$.
For fixed $L\ge2$ and large $N\in\Rr_0$, summing from $N$ in either direction therefore gives $0\le U_n-u_n=O_L(1)$ throughout $[N/L,LN]$.
The bound $U_n-u_n\le\ln D$ is exactly~\eqref{eq:localgrowth}.
Hence a fixed $D$ works on the union of these intervals and $\Rr_0$, which we take as $\Rr$.
Theorem~\ref{thm:quant} gives the required edge bounds.
\end{proof}

\begin{lemma}[Lazebnik, Ustimenko, and Woldar~{\cite[Corollary~3.3]{LUW}}]\label{lem:LUW}
For fixed $\ell\ge2$, $\ex(n,C_{2\ell})=\Omega(n^{1+2/(3\ell-3+\eps_\ell)})$, where $\eps_\ell$ is zero for odd $\ell$ and one for even $\ell$.
\end{lemma}

For $H=C_{2\ell}$ every proper subgraph is a forest, so the cycle itself attains $m_2(H)$.
Thus $b_H=1+1/(2\ell-1)<1+2/(3\ell-3+\eps_\ell)\le\beta_-(H)$ by Lemma~\ref{lem:LUW}.
Taking $b_H<\tau<\beta_-(H)$ in Corollary~\ref{cor:density} gives positive lower logarithmic density.
For $C_8$, $b_H=8/7$ and $\beta_-(H)\ge6/5$.
As $\tau$ decreases to $8/7$, the bound $(6/5-\tau)/(2-\tau)$ tends to $1/15$, so we obtain a set of lower logarithmic density at least $d$ for any $0<d<1/15$.

\section{How the number and size of graphs vary with the order}\label{sec:variation}

We return to the graphs $F$ and $H$ of Sections~\ref{sec:forbid} and~\ref{subsec:sparse} and retain the hypotheses on the construction stated before Theorem~\ref{thm:sparse}.
Let $\mathcal S$ be the set of integers $n\ge2$ for which $f_n(H)\ge 2^{c\ex(n,H)\log n}$, with $c$ as in Theorem~\ref{thm:sparse}(i).
For each $n_0$ given by part~(i), put $X=\lfloor n_0^{1+\delta_0}\rfloor$. Then $|\mathcal S\cap[X]|\ge X-n_0+1$ and
\[
 \sum_{\substack{n\le X\\ n\in\mathcal S}}\frac1n
 \ge \ln(X/n_0)=\left(\frac{\delta_0}{1+\delta_0}+o(1)\right)\ln X.
\]
Since $n_0/X\to0$, the upper natural density $\limsup_{X\to\infty}|\mathcal S\cap[X]|/X$ is one. The upper logarithmic density is at least $\delta_0/(1+\delta_0)$.
Part~(ii) with $g(n)=C/\log n$ for all large $n$ also gives infinitely many orders at which $\log f_n(H)=\Theta(\ex(n,H))$.

\subsection{The effect of the fiber size}\label{subsec:ordersF}

Use $a$, $v_*$, and $\zeta$ as in Section~\ref{sec:orders}.
Taking $t=\lfloor v_*^\zeta\rfloor$ in~\eqref{eq:window} and using the lifts gives
\[
 \ex(v_*,F)\asymp v_*^{1+a}
 \quad\text{and}\quad
 \ex(tv_*,F)\asymp tv_*^{1+a}\asymp (tv_*)^{1+a/(1+\zeta)}.
\]
In particular, $\beta_-(F)\le 1+a/(1+\zeta)<1+a=\beta_+(F)$, where the last equality also uses the bound $\ex(n,F)=O(n^{1+a})$.
Thus $F$ has no Turán exponent.

We can also determine the minimum rate of growth under multiplication of the order by a fixed integer.
For every integer $L\ge2$, we have
\[
 \liminf_{j\to\infty}\frac{\ex(Lj,F)}{\ex(j,F)}=L.
\]
Indeed, since $F$ is connected, the disjoint union of $L$ copies of an extremal $F$-free graph on $j$ vertices is $F$-free, so $\ex(Lj,F)\ge L\ex(j,F)$.
Conversely, taking $t=1$ and $t=L$ in Section~\ref{sec:orders} gives $\ex(Lv_*,F)/\ex(v_*,F)\to L$.
It follows that~\eqref{eq:growth} fails for every $L\ge2$.

At orders comparable to $v_*$, both bounds in~\eqref{eq:interval} hold.

\begin{corollary}\label{cor:bothorders}
For the graph $F$ of Section~\ref{sec:forbid}, the conclusion of Theorem~\ref{thm:main} holds on a set of positive upper logarithmic density.
For each fixed $L\ge2$, we may choose this set to contain $[v_*/L,Lv_*]\cap\mathbb N$ for every sufficiently large order $v_*$ of the incidence graphs in Section~\ref{sec:orders}.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:FMS}, $\ex(n,F)/n^{b_F}\to\infty$. Since $\ex(n,F)=O(n^{1+a})$, we have $b_F<1+a=\beta_+(F)$.
The first assertion now follows by applying Corollary~\ref{cor:density} with any exponent strictly between $b_F$ and $1+a$.

For the second assertion, we fix a sufficiently large order $v_*$ in this sequence.
If $v_*/L\le n\le v_*$, then averaging over induced subgraphs gives $\ex(n,F)\ge(n/v_*)^2\ex(v_*,F)/2$.
If $v_*\le n\le Lv_*$, then $\ex(n,F)\ge\ex(v_*,F)$ by monotonicity.
In either case, $\ex(n,F)\ge c_L n^{1+a}$ for some constant $c_L>0$ independent of $v_*$.
Since $\ex(j,F)\le Cj^{1+a}$ for every $2\le j\le n$ and some fixed $C$, condition~\eqref{eq:power} holds with exponent $1+a$ and $A=Cn^{1+a}\le(C/c_L)\ex(n,F)$.
It follows from Theorem~\ref{thm:quant} that both bounds hold throughout these intervals.
We may therefore add all these intervals to the set obtained in the first part of the proof, taking the smaller of the two values of each constant.
\end{proof}

\begin{corollary}\label{cor:slow}
Let $v_*$ and $\zeta$ be as in Section~\ref{sec:orders}, and let $n=tv_*$, where $t\to\infty$ at any rate subject to $t\le v_*^\zeta$.
Then almost all $G\in\calF_n(F)$ have $(1+o(1))\ex(n,F)$ edges.
\end{corollary}

\begin{proof}
The lifts and~\eqref{eq:window} give $\ex(n,F)\sim nd$. For any fixed $\eps>0$, Lemma~\ref{lem:count} with~\eqref{eq:window} gives an exceptional proportion at most $\exp(-\Omega_\eps(nd\ln t))$ since $\ln t\to\infty$.
\end{proof}

For bounded $t$, Corollary~\ref{cor:bothorders} keeps the ratio $e(G)/\ex(tv_*,F)$ bounded away from both zero and one with probability tending to one.

\subsection{The role of connectedness at the lower bound}\label{subsec:disjoint}

We next show that a disconnected forbidden graph allows an exponentially small exceptional proportion when the typical number of edges has order $\ex(n,H)/\log n$.

\begin{corollary}\label{cor:disjoint}
There is a fixed bipartite graph $H_{\rm d}$ with two connected components, each containing a cycle, for which both conclusions of Theorem~\ref{thm:sparse} hold.
Moreover, there are constants $c,C,\eta>0$ and infinitely many orders $n$ for which a uniformly chosen $G\in\calF_n(H_{\rm d})$ satisfies
\[
 \mathbb{P}\left(c\,\frac{\ex(n,H_{\rm d})}{\log n}\le e(G)\le
 C\,\frac{\ex(n,H_{\rm d})}{\log n}\right)
 \ge1-\exp\bigl(-\eta\ex(n,H_{\rm d})\bigr).
\]
\end{corollary}

\begin{proof}
Take $H_{\rm d}=F\sqcup J$ and $G\in\calF_n(H_{\rm d})$. If $G$ contains a copy of $F$, deleting that copy's $p=v(F)$ vertices leaves a $J$-free graph. At most $pn$ edges meet these vertices. Thus
\[
 \begin{gathered}\max\{\ex(n,F),\ex(n,J)\}\le\ex(n,H_{\rm d})
 \le\max\{\ex(n,F),\ex(n,J)\}+pn,
 \\
 |\calF_n(H_{\rm d})\setminus\calF_n(F)|\le n^p 2^{pn} f_{n-p}(J).
 \end{gathered}
\]
Indeed we can list the vertices, the edges meeting them and the remaining graph, allowing repeated counts.
By~\eqref{eq:global} and~\cite[Theorem~2]{FMS}, the last bound is at most $\exp(Kn^{1+a_2})$.

In Section~\ref{subsec:sparse}, take $z=0$ when $G$ is $F$-free and $z=n$ otherwise.
The extremal comparison~\eqref{eq:compare} still holds. The product inequality~\eqref{eq:product} holds for these two values because every $F$-free graph is $H_{\rm d}$-free.
The same choices of intervals and the same count therefore prove (i) and (ii), with $\mathbb P(z=n)\le\exp(3nd-nd\ln t/2)$.
When $g(n)=C/\log n$ for large $n$, we have $\ex(n_i,H_{\rm d})\asymp n_id\ln t$ by~\eqref{eq:crossing}.
For $z=0$ the upper bound is deterministic by~\eqref{eq:window}, and the lower bound with $\eps=1/2$ fails with probability at most $\exp(-\Omega(nd\ln t))$ by Lemma~\ref{lem:count}.
This proves the last assertion.
\end{proof}

The following argument for connected graphs is independent of the construction. It rules out the exponential error bound in Corollary~\ref{cor:disjoint}.
Suppose $L$ is connected and contains a cycle and, along some sequence of orders $n$, almost all $G\in\calF_n(L)$ satisfy
\[
 e(G)\le C\,\frac{\ex(n,L)}{\log n}
\]
for a fixed $C>0$.
Fix $A>\sqrt C$ and put $s=\lceil An/\sqrt{\log n}\rceil$.
Averaging over induced subgraphs gives
\[
 \ex(s,L)\ge \frac{s(s-1)}{n(n-1)}\ex(n,L)>C\,\frac{\ex(n,L)}{\log n}
\]
for large $n$.
Since $L$ is connected, we may take the disjoint union of a fixed extremal graph on $s$ vertices and any $L$-free graph on the remaining vertices.
Each resulting graph violates the displayed upper bound.

To bound $f_{n-s}(L)$ from below, take a uniform $s$-subset of $[n]$.
For any graph satisfying the upper bound, the expected number of edges meeting this subset is at most $2Cs\ex(n,L)/(n\log n)$, since each edge is met with probability at most $2s/n$.
By Markov's inequality and averaging, some fixed $s$-subset meets at most twice this many edges in at least a quarter of all graphs in $\calF_n(L)$.
For these graphs, listing the edges incident with the subset takes $O(s\ex(n,L)/n)$ bits, and the remaining graph has at most $f_{n-s}(L)$ choices.
Taking this same subset for the extremal graph above shows that the exceptional proportion is at least
\[
 \frac{f_{n-s}(L)}{f_n(L)}
 \ge 2^{-O(s\ex(n,L)/n)}
 =2^{-O(\ex(n,L)/\sqrt{\log n})}.
\]
This exceeds $\exp(-\eta\ex(n,L))$ for any fixed $\eta>0$ and all large orders in the sequence.

\section{Concluding remarks}\label{sec:endpos}

By Theorem~\ref{thm:upper}, a bound of the form $\log f_n(H)=O(\ex(n,H))$ gives the upper bound in~\eqref{eq:interval}.
For the lower bound, knowing only the independence number of a hypergraph and its number of independent sets does not suffice.

For $j\ge2$, take an independent set $U$ of size $j$ and $m=\lceil 2j/\log j\rceil$ disjoint cliques of order $j$.
Join every vertex of $U$ to every vertex in the cliques.
Each independent set lies in $U$ or has at most one vertex in each clique and no vertex in $U$.
Since $m=o(j)$, the independence number is $j$ for large $j$.
The number of independent sets is
\[
 2^j+(j+1)^m-1=2^{(2+o(1))j},
\]
where we subtract one because both terms count the empty set.
Only $2^j$ sets lie in $U$, so almost all independent sets have size at most $m=o(j)$.

For the graph in Theorem~\ref{thm:sparse}, taking $g(n)=C/\log n$ for all large $n$ in part~(ii) gives a sequence along which $\log f_n(H)=\Theta(\ex(n,H))$, yet $e(G)/\ex(n,H)$ tends to zero in probability for a uniformly chosen $G\in\calF_n(H)$.
Part~(i) precludes the same counting bound at all large orders. This leaves the following question.

\begin{question}\label{q:global-lower}
Let $H$ be a fixed bipartite graph containing a cycle.
Suppose that $\log f_n(H)=O(\ex(n,H))$ as $n\to\infty$.
Does there exist a constant $c=c(H)>0$ such that almost all $G\in\calF_n(H)$ satisfy $e(G)\ge c\ex(n,H)$?
\end{question}

\phantomsection
\pdfbookmark[1]{References}{bib}

\end{document}